\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{pairink}{HTML}{1F5AA6}
\definecolor{pairfill}{HTML}{DCEAF7}
\definecolor{warmaccent}{HTML}{B84A0C}
\definecolor{warmfill}{HTML}{FDECE0}
\definecolor{midgray}{HTML}{6E757C}
\definecolor{lightrule}{HTML}{C6CCD4}

\newcommand{\papertitle}{Finite-Temperature Pair Order and Superfluid Stiffness\\[0.14em]
  in the Doped Attractive Fermi--Hubbard Model}
\newcommand{\pdfpapertitle}{Finite-Temperature Pair Order and Superfluid Stiffness in the Doped Attractive Fermi-Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 30, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Finite-temperature pair off-diagonal long-range order, algebraic correlations, and superfluid stiffness in the doped attractive Fermi-Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{phthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{phrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{phthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{phrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathbb E}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\nel}{n_{\mathrm{el}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.0pt}{17.0pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Away from half filling, doping the attractive Fermi--Hubbard model breaks the bipartite \(SO(4)\) degeneracy between \(s\)-wave pairing and checkerboard charge order, yet holding a strictly positive hopping-to-attraction ratio \(t/U\) fixed in the thermodynamic limit makes naive truncation to an effective bosonic Hamiltonian insufficient, owing to the extensive error from virtual pair breaking. Directly from the microscopic nearest-neighbor Hamiltonian on square and simple cubic tori of sufficiently large odd or even side length \(L\), evaluated in the unrestricted grand-canonical Gibbs state over the full \(4^V\)-dimensional fermionic Fock space (\(V = L^d\)), we prove that a finite-temperature paired superfluid phase emerges in a dilute strong-attraction regime (mean electron density \(\nel = \langle N \rangle / V \in (0, 1/2)\), well below half filling \(\nel = 1\)). Specifically, with dimension-dependent chemical potentials \(\mu_d = -U/2 + (\nu - 4 d) J / 2\) (\(J = 2 t^2 / U\)), any sufficiently small \(\nu > 0\), sufficiently small \(t/U > 0\) (depending on \(\nu\)), and sufficiently large \(\nu \beta J\) fixed as \(L \to \infty\) produce a sharp dimensional contrast above a temperature-independent side-length cutoff: in three dimensions, uniform \(s\)-wave off-diagonal long-range order holds, with both the on-site pair correlation \(\langle b_x^\dagger b_y \rangle\) (\(b_x = c_{x\downarrow} c_{x\uparrow}\)) and uniform pair-mode density \(m_L = V^{-2}\sum_{x, y} \langle b_x^\dagger b_y \rangle\) bounded below by a positive constant proportional to \(\nu^{3/2}\) uniformly in separation, system size, and admissible temperature; in two dimensions, Berezinskii--Kosterlitz--Thouless (BKT) type quasi-long-range order holds, with explicit upper and lower power-law bounds on \(\langle b_x^\dagger b_y \rangle\) in the periodic maximum-norm distance (with temperature-independent lower-bound and temperature-dependent upper-bound exponents) while \(V m_L \to \infty\) and \(m_L \to 0\) as \(L \to \infty\) at each fixed admissible temperature. Above the same cutoff in both dimensions, two-sided bounds on the pair helicity modulus (superfluid stiffness, defined as \(L^2 / V\) times the zero-twist grand-potential curvature under common Peierls phases \(\pm\varphi/(2L)\) on oppositely oriented bonds for both spins) yield a strictly positive, volume-independent lower bound along every coordinate axis for all sufficiently large \(L\) at each fixed admissible temperature. Rather than projecting onto effective bosons, we subtract the response to opposite Peierls phases for the two spins from the physical common-phase response: this cancels the diamagnetic term, while the pair-breaking energy drives the opposite-phase response to decay exponentially in \(L\). Both the pair correlation and the resulting response difference then arise as the continuum imaginary-time limit of a single nonnegative spacetime ensemble of squared real determinants (and their cofactors and derivatives) over the full two-spin trace, controlled through microscopic variational bounds, conditional integer-current representations (using three-dimensional random-path overlap estimates and two-dimensional multiscale shifts), and conditional winding-number variances (summed across parallel planes in three dimensions). The fermionic anticommutation relations, microscopic Peierls response, and simultaneous low-temperature pairing and stiffness bounds are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The attractive Fermi--Hubbard model~\cite{hubbard1963,micnas1990} is the canonical lattice Hamiltonian for \(s\)-wave fermion pairing, superfluidity, and the crossover between weak-coupling Bardeen--Cooper--Schrieffer pairing~\cite{bcs1957} and strong-coupling condensation of tightly bound pairs~\cite{leggett1980,nsr1985,robaszkiewicz1981}. On a \(d\)-dimensional periodic hypercubic lattice \(\Lambda_L = (\Z/L\Z)^d\) of volume \(V = L^d\), the model couples spin-\(1/2\) electrons through nearest-neighbor hopping \(t > 0\) and an on-site attraction of magnitude \(U > 0\),
\begin{equation}\label{eq:intro-H}
  H
  = -t \sum_{x \in \Lambda_L} \sum_{i = 1}^{d} \sum_{\sigma \in \{\uparrow, \downarrow\}}
    \bigl(c_{x + e_i, \sigma}^\dagger c_{x\sigma} + c_{x\sigma}^\dagger c_{x + e_i, \sigma}\bigr)
    - U \sum_{x \in \Lambda_L} n_{x\uparrow} n_{x\downarrow}
    - \mu N,
\end{equation}
acting on the full \(4^V\)-dimensional fermionic Fock space. In three dimensions, the model is expected to display a finite-temperature phase transition to on-site \(s\)-wave off-diagonal long-range order (ODLRO)~\cite{yang1962} with nonzero superfluid stiffness (helicity modulus)~\cite{fbj1973}; in two dimensions, continuous \(U(1)\) symmetry prohibits true finite-temperature ODLRO~\cite{mermin1966,hohenberg1967,komaTasaki1992}, yet away from half filling the model is expected to enter a Berezinskii--Kosterlitz--Thouless (BKT) superfluid phase~\cite{berezinskii1972,kt1973} characterized by algebraic pair correlations and positive superfluid stiffness. Extensive quantum Monte Carlo calculations support this picture in both two~\cite{scalettar1989,moreo1991,assaad1994,paiva2004,fontenele2022,he2026} and three~\cite{sewer2002} dimensions, and ultracold atomic realizations in optical lattices probe pairing, correlations, and lattice superfluidity in~\eqref{eq:intro-H}~\cite{mitra2018,hartke2023,zhu2026}.

\subsection{Prior rigorous work and the half-filling barrier}\label{subsec:intro-prior}

Despite the apparent simplicity of~\eqref{eq:intro-H} and its central role in condensed matter physics, distinguishing local pair formation from long-range phase coherence and positive superfluid stiffness in a thermal state has long remained challenging, and prior rigorous pairing theorems have relied on exact half filling, ground-state symmetries, or imbalanced bipartite lattice geometries.

In his landmark work~\cite{lieb1989}, Lieb used spin-space reflection positivity to prove that the attractive Hubbard ground state at every even electron number is a unique spin singlet, while for the half-filled repulsive model on bipartite lattices with unequal sublattice sizes \(\abs{\Lambda_A} \ne \abs{\Lambda_B}\) the ground state has total spin \(\abs{\abs{\Lambda_A} - \abs{\Lambda_B}} / 2\). Yang~\cite{yang1989} constructed exact excited eigenstates exhibiting staggered \(\eta\)-pairing ODLRO, and Yang and Zhang~\cite{yangZhang1990} identified the full \(SO(4)\) pseudospin-plus-spin symmetry at \(\mu = -U/2\) (exact half filling, \(\nel = 1\)) on bipartite lattices, under which on-site \(s\)-wave pairing and checkerboard charge-density-wave (CDW) order are exactly degenerate. Using reflection-positivity bounds, Kubo and Kishi~\cite{kuboKishi1990} proved an upper bound on the spin susceptibility of the attractive Hubbard model and, for the half-filled repulsive model on bipartite lattices, upper bounds on the charge and on-site pairing susceptibilities.

On certain bipartite lattices with an extensive sublattice imbalance, Shen and Qiu~\cite{shenQiu1993} established ground-state ODLRO in the attractive model over a finite interval of electron fillings, while Shen, Qiu, and Tian~\cite{shenQiuTian1994} proved a related ferrimagnetic long-range order theorem for the half-filled repulsive model (connected to the attractive model via a partial particle-hole transformation). Goto, Koma, and Yoshida~\cite{gky2026} worked directly in the grand-canonical ensemble on imbalanced bipartite lattices to prove ground-state ODLRO at half filling, gapless pairing excitations at macroscopic deviation from half filling, and a single-fermion spectral gap for specific excitations in the strong-coupling dilute even-particle regime. On arbitrary graphs at strong coupling, Grover~\cite{grover2026} recently derived a volume-uniform lower bound on the half-filled Mott charge gap together with exponentially small ground-state \(\pi\)-flux sensitivity on finite-range tori, with attractive-model analogues exchanging spin and charge (giving a spin gap and exponentially small ground-state spin-flux sensitivity).

Very recent strong-coupling preprints have also established long-range order at exact half filling on standard hypercubic lattices \(\Z^d\). Mishra and Senthilkumar~\cite{mishra2026} prove strong-coupling ground-state N\'eel order in the half-filled repulsive Hubbard model for every \(d \ge 3\) (together with a two-dimensional square-lattice result as \(U/t \to \infty\) via the Heisenberg limit) and positive-temperature N\'eel order in \(d \ge 4\), while Goel~\cite{goel2026} reports a volume-uniform lower bound on the staggered spin structure factor per site in the symmetric grand-canonical state of the half-filled repulsive model for every \(d \ge 3\) at sufficiently large \(U/t\) and \(0 < T \le c_d t^2 / U\). On a bipartite torus, the partial particle-hole (Shiba) transformation \(c_{x\downarrow} \mapsto \varepsilon_x c_{x\downarrow}^\dagger\) (with \(\varepsilon_x\) the checkerboard sign) maps \(b_x\) to \(\varepsilon_x c_{x\downarrow}^\dagger c_{x\uparrow}\), so at exact half filling the squared transverse N\'eel order parameter corresponds to the uniform pair-mode density \(m_L\) of the attractive model. For the doped model of Theorem~\ref{thm:main}, however, the same transformation introduces a nonzero Zeeman field \(-(\mu + U/2)(N_\uparrow - N_\downarrow)\) (up to a constant, with \(N_\sigma = \sum_x n_{x\sigma}\)), and odd periodic tori admit no bipartite sign \(\varepsilon_x\) at all. Consequently, half-filled zero-field results do not imply pointwise lower bounds on \(G(x, y)\) at \(\nel < 1/2\), two-dimensional algebraic correlations, or positive pair superfluid stiffness.

At finite temperature in low dimensions, Koma and Tasaki~\cite{komaTasaki1992} extended the complex-rotation method of McBryan and Spencer~\cite{mcbryan1977} to prove exponential decay in one dimension and power-law upper bounds in two dimensions on superconducting and magnetic correlations for a broad class of Hubbard models. While the two-dimensional upper bound rules out finite-temperature ODLRO, it allows both exponential and algebraic decay; the lower bound in~\eqref{eq:bkt-2d} excludes exponential decay throughout our low-temperature regime.

Doping~\eqref{eq:intro-H} away from half filling fundamentally alters both the physics and the mathematical requirements:
\begin{enumerate}
  \item \emph{Breaking of pseudospin degeneracy without spatial reflection positivity.} Away from \(\mu = -U/2\) on bipartite lattices, doping explicitly breaks the \(SO(4)\) pseudospin symmetry relating superconducting and CDW order, physically favoring \(s\)-wave pairing over CDW order and enabling a two-dimensional BKT transition~\cite{scalettar1989,moreo1991,assaad1994,micnas1990}. Our proof does not rely on the spatial reflection-positivity assumptions used in conventional infrared-bound arguments~\cite{dls1978,fils1978}, and works identically on periodic tori of odd side length \(L\), which admit no bipartite sublattice partition at all.
  \item \emph{Positive temperature versus ground state.} Ground-state proofs exploit singlet uniqueness or spectral-gap properties that do not carry directly to thermal states at \(T = \beta^{-1} > 0\). At fixed positive temperature, controlling both long-range correlations and the Peierls free-energy curvature requires retaining thermal fluctuations in the full unrestricted Fock space.
  \item \emph{Fixed microscopic hopping-to-attraction ratio.} At strong attraction \(U \gg t\), second-order virtual hopping through the broken-pair sector generates an effective pair hopping of scale \(J = 2t^2/U\)~\cite{robaszkiewicz1981,nsr1985,micnas1990}. However, replacing the electronic Hamiltonian~\eqref{eq:intro-H} by an effective hard-core boson Hamiltonian leaves an energy error per site \(\delta > 0\) whose direct partition-function comparison incurs an extensive factor \(\exp(\beta V \delta)\) as \(L \to \infty\) or \(\beta \to \infty\) whenever \(t/U > 0\) is held fixed. Establishing volume-uniform correlation and stiffness bounds at strictly positive \(t/U\) therefore requires keeping the exact electronic Gibbs weights intact throughout the thermodynamic limit.
\end{enumerate}

\subsection{Summary of results and proof architecture}\label{subsec:intro-overview}

In this paper we establish unconditionally, directly from the microscopic Hamiltonian~\eqref{eq:intro-H} on both two-dimensional square tori \(\Lambda_L = (\Z/L\Z)^2\) and three-dimensional simple cubic tori \(\Lambda_L = (\Z/L\Z)^3\) of sufficiently large integer side length \(L \ge 4\) (odd and even alike), a simultaneous low-temperature pairing and superfluidity theorem in the dilute strong-attraction regime. Parameterizing the chemical potential by
\begin{equation}\label{eq:intro-scale}
  J = \frac{2 t^2}{U},
  \qquad
  \mu_d = -\frac{U}{2} + \frac{(\nu - 4 d) J}{2},
\end{equation}
and defining the interparticle length scale \(s = \lceil K / \sqrt{\nu} \rceil\), density scales \(\rho_3 = \nu\) and \(\rho_2 = \nu \log s\), and temperature threshold \(D_K = 10^{24} + 128 \cdot 256 (K + 1)^2\) for any fixed \(K \ge 10^{25}\), our main result (Theorem~\ref{thm:main}, together with the microscopic foundation in Proposition~\ref{prop:micro}) proves that for all sufficiently small \(\nu \in (0, \nu_0(K)]\) there exists a common positive coupling threshold \(\varepsilon(K, \nu) > 0\) for both \(d = 2\) and \(d = 3\) such that whenever \(0 < t / U < \varepsilon\), the following hold across all integer side lengths \(L \ge L_0(K, \nu, t, U)\) (temperature-independently) and all inverse temperatures \(\beta > 0\) satisfying \(\nu (\beta J) \ge D_K\):
\begin{itemize}
  \item \emph{Strict dilution away from half filling:} the grand-canonical electron density satisfies \(\rho_d / 1{,}600{,}000 \le \nel \le 525{,}000\,\rho_d\) and \(\nel < 1/2\) (whereas half filling is \(\nel = 1\)).
  \item \emph{Three-dimensional on-site pair ODLRO:} both the equal-time pair correlation \(G(x, y) = \langle b_x^\dagger b_y \rangle\) (\(b_x = c_{x\downarrow} c_{x\uparrow}\)) and the spatially uniform pair mode density \(m_L = V^{-2}\sum_{x, y} G(x, y)\) satisfy \(G(x, y) \ge c_3 \nu^{3/2}\) and \(m_L \ge c_3 \nu^{3/2}\) for an explicit constant \(c_3(K) > 0\), uniformly over all sites and large volumes.
  \item \emph{Two-dimensional BKT-type algebraic correlations:} \(G(x, y)\) obeys two-sided power-law bounds \(c_2 \nu (1 + R(y - x))^{-\alpha} \le G(x, y) \le 1{,}200{,}000\,\rho_2 (1 + R(y - x))^{-\gamma}\) in the periodic \(\ell^\infty\) distance \(R\), with explicit \(c_2(K) > 0\), \(\alpha \in (0, 1)\), and \(\gamma = [16{,}000{,}000{,}000\,(\beta J)\rho_2]^{-1} > 0\); at every fixed \(\beta\) in the window, the uniform pair mode occupation \(N_{0, L} = V m_L\) diverges to \(+\infty\) while the condensate density \(m_L\) tends to \(0\) as \(L \to \infty\).
  \item \emph{Positive superfluid stiffness along every axis:} applying an equal single-electron Peierls phase \(a = \varphi/(2L)\) to both spin species along coordinate axis \(i\), the finite-volume pair helicity modulus \(\Upsilon_{d, L, i} = (L^2/V) F_i''(0)\) satisfies \((256 b_d \beta)^{-1} - 65{,}536 J L^d 2^{-L} \le \Upsilon_{d, L, i} \le C_d J \rho_d\) (with \(b_3 = 128 s\), \(b_2 = 1\), \(C_3 = 160{,}000{,}000\), \(C_2 = 110{,}000{,}000\)). Hence at every fixed finite \(\beta\) in the window, there exists \(L_1(K, \nu, t, U, \beta) \ge L_0\) such that \(\Upsilon_{3, L, i} \ge (512 b_3 \beta)^{-1} > 0\) and \(\Upsilon_{2, L, i} \ge (512 \beta)^{-1} > 0\) uniformly for all \(L \ge L_1\) and every axis \(i\).
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.45,1.05) rectangle (8.45,5.85);

  \fill[pairfill] (1.45,1.05) -- (6.25,1.05) -- (6.25,4.05) -- cycle;

  \draw[pairink,line width=1.35pt] (1.45,1.05) -- (6.25,4.05);
  \draw[pairink,densely dashed,line width=0.95pt] (6.25,1.05) -- (6.25,4.05);

  \draw[pairink,fill=white,line width=0.85pt] (1.45,1.05) circle (2.0pt);
  \fill[pairink] (6.25,4.05) circle (2.0pt);

  \draw[midgray,dotted,line width=0.75pt] (6.25,4.05) -- (7.85,5.05);

  \node[anchor=south east,font=\fontsize{6.9pt}{8.3pt}\selectfont\bfseries,text=pairink,align=right]
    at (6.12,1.22)
    {Certified pairing\\[-0.5pt]
     \normalfont\fontsize{6.4pt}{7.7pt}\selectfont\(3\mathrm{D}\) ODLRO,\; \(2\mathrm{D}\) BKT\\[-0.5pt]
     \normalfont\fontsize{6.4pt}{7.7pt}\selectfont\(\Upsilon_{d,L,i} > 0\),\; \(\nel < 1/2\)};

  \node[anchor=south,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=pairink,rotate=32.0]
    at (3.95,2.78) {\((\beta J)^{-1} = \nu / D_K\)};

  \node[anchor=center,font=\fontsize{6.6pt}{7.9pt}\selectfont,text=subgray,align=center]
    at (4.05,4.05) {Unproved\\[-0.5pt]higher-\(T\) regime};
  \node[anchor=center,font=\fontsize{6.5pt}{7.8pt}\selectfont,text=subgray,align=center]
    at (7.38,2.50) {Higher density\\[-0.5pt](unproved)};

  \draw[pairink,line width=1.35pt] (2.25,5.48) -- (2.73,5.48);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (2.80,5.48) {Thermal cutoff \(\nu\beta J = D_K\)};
  \draw[pairink,densely dashed,line width=0.95pt] (2.25,5.08) -- (2.73,5.08);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (2.80,5.08) {Dilution bound \(\nu = \nu_0(K)\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.53,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.45,1.05) rectangle (8.45,5.85);

\foreach \x in {1.45,3.05,4.65,6.25,7.85} {
  \draw[black,line width=0.55pt] (\x,1.05) -- (\x,1.19);
  \draw[black,line width=0.55pt] (\x,5.85) -- (\x,5.71);
}
\foreach \x in {2.25,3.85,5.45,7.05} {
  \draw[black,line width=0.4pt] (\x,1.05) -- (\x,1.13);
  \draw[black,line width=0.4pt] (\x,5.85) -- (\x,5.77);
}
\foreach \y in {1.05,2.55,4.05,5.55} {
  \draw[black,line width=0.55pt] (1.45,\y) -- (1.59,\y);
  \draw[black,line width=0.55pt] (8.45,\y) -- (8.31,\y);
}
\foreach \y in {1.80,3.30,4.80} {
  \draw[black,line width=0.4pt] (1.45,\y) -- (1.53,\y);
  \draw[black,line width=0.4pt] (8.45,\y) -- (8.37,\y);
}

\node[anchor=north,font=\scriptsize] at (1.45,0.96) {\(0\)};
\node[anchor=north,font=\scriptsize] at (3.85,0.96) {\(\nu_0/2\)};
\node[anchor=north,font=\scriptsize] at (6.25,0.96) {\(\nu_0(K)\)};
\node[anchor=north,font=\footnotesize] at (4.95,0.42) {Chemical-potential parameter \(\nu\)};

\node[anchor=east,font=\scriptsize] at (1.37,1.05) {\(0\)};
\node[anchor=east,font=\scriptsize] at (1.37,4.05) {\(\nu_0/D_K\)};
\node[rotate=90,anchor=south,font=\footnotesize] at (0.34,3.45) {Dimensionless temperature \((\beta J)^{-1}\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.05,5.80) {(b)};

\node[anchor=west,font=\fontsize{7.2pt}{8.4pt}\selectfont\bfseries,text=pairink] at (9.62,5.60)
  {Equal-spin pair twist (\(\Upsilon_{+,i}\))};

\draw[black,line width=0.75pt] (9.68,4.78) -- (15.15,4.78);
\foreach \x in {10.15,11.35,12.55,13.75} {
  \fill[pairink] (\x,4.78) circle (2.2pt);
}
\draw[pairink,->,line width=0.95pt] (10.25,4.94) to[bend left=22] (11.25,4.94);
\draw[pairink,->,line width=0.95pt] (11.45,4.94) to[bend left=22] (12.45,4.94);
\draw[pairink,densely dashed,->,line width=0.9pt] (10.25,4.62) to[bend right=22] (11.25,4.62);
\draw[pairink,densely dashed,->,line width=0.9pt] (11.45,4.62) to[bend right=22] (12.45,4.62);
\node[anchor=west,font=\fontsize{6.5pt}{7.6pt}\selectfont,text=pairink] at (13.95,5.10) {\(\uparrow:\; \ee^{+\ii\varphi/(2L)}\)};
\node[anchor=west,font=\fontsize{6.5pt}{7.6pt}\selectfont,text=pairink] at (13.95,4.46) {\(\downarrow:\; \ee^{+\ii\varphi/(2L)}\)};

\node[anchor=west,font=\fontsize{7.2pt}{8.4pt}\selectfont\bfseries,text=warmaccent] at (9.62,3.82)
  {Opposite-spin twist (\(\Upsilon_{-,i}\))};

\draw[black,line width=0.75pt] (9.68,2.92) -- (15.15,2.92);
\draw[warmaccent,line width=1.1pt] (10.75,2.52) -- (10.75,3.32);
\draw[warmaccent,line width=1.1pt] (13.35,2.52) -- (13.35,3.32);
\foreach \x in {10.15,11.35,12.55,13.75} {
  \draw[black,fill=white,line width=0.75pt] (\x,2.92) circle (2.2pt);
}
\draw[warmaccent,<->,line width=0.75pt] (10.82,3.20) -- (13.28,3.20);
\node[anchor=south,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=warmaccent] at (12.05,3.22) {\(\lfloor L/2 \rfloor\)};
\node[anchor=north,font=\fontsize{6.4pt}{7.5pt}\selectfont,text=warmaccent] at (12.05,2.48)
  {\(\abs{\Upsilon_{-,i}} \le 65{,}536\,J L^d 2^{-L}\)};
\node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=warmaccent] at (13.88,3.16) {\(\uparrow: +L a\)};
\node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=warmaccent] at (13.88,2.68) {\(\downarrow: -L a\)};

\draw[pairink!55,line width=0.6pt] (9.62,1.98) -- (15.45,1.98);
\draw[pairink!55,line width=0.6pt] (9.62,1.02) -- (15.45,1.02);
\node[anchor=center,font=\fontsize{6.6pt}{8.4pt}\selectfont,text=black,align=center]
  at (12.54,1.50)
  {\(\Upsilon_{+,i} - \Upsilon_{-,i} = \lim_{n\to\infty}\dfrac{\beta}{V Z_n}\sum_T p(T)\,\dot T_0^2\)\\[2pt]
   \color{pairink}\(T_0 = \det M_T \in \R,\quad p(T)T_0^2 \ge 0\ (U > 0,\text{ fine }n)\)};
\end{tikzpicture}
\caption{Certified parameter window and Peierls-difference mechanism for the doped attractive Fermi--Hubbard model~\eqref{eq:intro-H}. (a)~Certified low-temperature pairing region \(\nu(\beta J) \ge D_K\) for \(0 < \nu \le \nu_0(K)\) at fixed \(K \ge 10^{25}\) and \(0 < t/U < \varepsilon(K, \nu)\), where strict dilution (\(\nel < 1/2\)), three-dimensional ODLRO, two-dimensional two-sided algebraic decay, and the remainder-corrected stiffness bounds hold simultaneously for all integer periods \(L \ge L_0(K, \nu, t, U)\) of either parity, and strictly positive stiffness \(\Upsilon_{d,L,i} \ge (512 b_d \beta)^{-1} > 0\) holds along every axis for each fixed allowed \(\beta\) and all \(L \ge L_1(K, \nu, t, U, \beta)\). Higher temperatures and higher densities (including half-filled CDW competition) remain outside the theorem and are left white. (b)~Comparing equal-spin (\(\Upsilon_{+,i}\), uniform bond phase \(a = \varphi/(2L)\)) and opposite-spin (\(\Upsilon_{-,i}\)) Peierls twists cancels the diamagnetic term; gauge concentration places accumulated opposite-spin phases \(\pm L a\) on two parallel seams separated by \(\lfloor L/2 \rfloor\), suppressing \(\abs{\Upsilon_{-,i}}\) exponentially in \(L\), while for \(U > 0\) and sufficiently fine time meshes \(n > \beta U V/2\) both \(\Upsilon_{+,i} - \Upsilon_{-,i}\) and \(G(x,y)\) emerge from a single real determinant-square ensemble with nonnegative weights \(p(T)(\det M_T)^2\).}
\label{fig:overview}
\end{figure}

Figure~\ref{fig:overview} summarizes both the certified parameter domain and the central structural idea of the proof. Rather than approximating the electronic model by an effective bosonic Hamiltonian before taking \(L \to \infty\), we retain the exact two-spin fermionic trace throughout. First, site-wise square completion, a reference pressure comparison, and a box Poincar\'e estimate control the pair Dirichlet energy and yield the density upper bound, while a unitarily dressed paired variational state yields the matching density lower bound and short-distance pair coherence (Section~\ref{sec:electronic}). Second, subtracting the opposite-spin twist response \(\Upsilon_{-,i}\) from the physical pair stiffness \(\Upsilon_{+,i}\) cancels the diamagnetic term; we prove that \(\abs{\Upsilon_{-,i}}\) decays exponentially in \(L\) because a spin imbalance must propagate between two distant seams, while for \(U > 0\) and fine time meshes \(n > \beta U V / 2\) both \(\Upsilon_{+,i} - \Upsilon_{-,i}\) and \(G(x, y)\) are realized simultaneously as limits of a single pinned imaginary-time ensemble with nonnegative weights \(p(T) T_0^2\), where \(T_0 = \det M_T\) is the real single-spin trace (Section~\ref{sec:determinant}). Third, on any fixed fine mesh we control local changes of \((\det M_T)^2\) via matched-interval block inverses and a singular-exterior Schur-complement formula, allowing paths to be erased and reinserted without accumulating volume-extensive errors. Fourth, an exact log-determinant factorization expresses the electronic weights as a nonnegative mixture of constrained binomial integer currents, which we compare by a hierarchical random-path overlap bound in three dimensions and by a Gaussian-plus-polymer multiscale shift decomposition in two dimensions (Section~\ref{sec:currents}). Finally, gauge-seam translation relates the real logarithmic derivative of \(\det M_T\) to lifted path displacements, and summing conditional variances across a stack of parallel planes recovers the physical volume normalization of \(\Upsilon_{d, L, i}\) in both dimensions (Section~\ref{sec:stiffness}).

We are explicit about what Theorem~\ref{thm:main} does not prove: the weak- and intermediate-coupling regime \(U/t \lesssim 1\), competition with checkerboard charge order near half filling, uniqueness or quantitative values of critical temperatures, exact two-dimensional decay exponents, the universal BKT jump \(2/\pi\), and a temperature-uniform (\(T \to 0\)) stiffness lower bound lie outside its scope. Section~\ref{sec:discussion} discusses these boundaries, resolves an earlier claimed obstruction to three-dimensional finite-temperature pairing via the distinction between staggered and uniform momentum~\cite{suZhao1995}, and outlines open problems. Formal verification of all three main results in Lean~4.36.0 is documented in Appendix~\ref{app:verification}, with the complete standalone Apache-2.0 formalization publicly available at \url{https://github.com/takkyu2/attractive-hubbard-pairing-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25771615}.

\section{Microscopic Model and Main Results}\label{sec:model}

This section defines the finite-volume electronic Hilbert space, Hamiltonian, thermal observables, and Peierls boundary twists, and states our complete set of rigorous results. All energies and inverse temperatures \(\beta = (k_{\mathrm{B}} T)^{-1} > 0\) are expressed in physical units, and \(U > 0\) denotes the positive magnitude of the on-site attraction.

\subsection{Fermionic Fock space and grand-canonical observables}\label{subsec:model-fock}

Let \(X\) be a finite vertex set equipped with a fixed total enumeration \(e_X : X \xrightarrow{\sim} \{0, \dots, \abs{X} - 1\}\). Denote the single-spin configuration space by \(\Omega_X = \{0, 1\}^X\) (cardinality \(2^{\abs{X}}\)) and the full two-spin configuration space by \(\mathcal{F}_X = \Omega_X \times \Omega_X\) (cardinality \(4^{\abs{X}}\)), so the associated single-spin and full Fock vector spaces \(\R^{\Omega_X}\) and \(\R^{\mathcal{F}_X} \cong \R^{\Omega_X} \otimes \R^{\Omega_X}\) have dimensions \(2^{\abs{X}}\) and \(4^{\abs{X}}\), respectively. For \(a \in \Omega_X\) and \(x \in X\), let \(\mathrm{flip}_x(a)\) toggle the occupation bit at \(x\), and define the Jordan--Wigner sign
\begin{equation}\label{eq:jw-phase}
  \phi_x(a) = \prod_{\substack{y \in X \\ e_X(y) < e_X(x)}} (-1)^{a_y}.
\end{equation}
The single-spin annihilation matrix \(f_x\) on \(\R^{\Omega_X}\) and the diagonal spin-up parity operator \(P_\uparrow\) are given by
\begin{equation}\label{eq:single-f}
  (f_x)_{a, b} =
  \begin{cases}
    \phi_x(a) & \text{if } a_x = 0 \text{ and } b = \mathrm{flip}_x(a),\\
    0 & \text{otherwise},
  \end{cases}
  \qquad
  (P_\uparrow)_{a, b} = \delta_{a, b} \prod_{x \in X} (-1)^{a_x}.
\end{equation}
Ordering all spin-up orbitals ahead of all spin-down orbitals on \(\R^{\mathcal{F}_X} \cong \R^{\Omega_X} \otimes \R^{\Omega_X}\), we define the real fermionic annihilation matrices, on-site pair annihilators, number operators, double-occupancy count, hopping operators, and pair-transfer operators by
\begin{equation}\label{eq:fermion-ops}
  c_{x\uparrow} = f_x \otimes I,
  \qquad
  c_{x\downarrow} = P_\uparrow \otimes f_x,
  \qquad
  b_x = c_{x\downarrow} c_{x\uparrow},
  \qquad
  n_{x\sigma} = c_{x\sigma}^{\mathsf{T}} c_{x\sigma},
\end{equation}
\begin{equation}\label{eq:global-ops}
  N = \sum_{x \in X} (n_{x\uparrow} + n_{x\downarrow}),
  \qquad
  D = \sum_{x \in X} n_{x\uparrow} n_{x\downarrow},
  \qquad
  b_x^\dagger b_y = b_x^{\mathsf{T}} b_y.
\end{equation}
Because \(c_{x\sigma}\) are real matrices, Hermitian conjugation coincides with transposition on real operators.

Now let \(X\) be a finite Abelian group and let \(\delta : I \to X\) specify the positive lattice step vectors indexed by a finite set \(I\). Each oriented nearest-neighbor arc \((x, i, \tau) \in X \times I \times \{+, -\}\) connects source \(x\) to destination \(x + \delta_i\) for \(\tau = +\) and source \(x + \delta_i\) to destination \(x\) for \(\tau = -\). The kinetic energy operator and the attractive Fermi--Hubbard Hamiltonian with parameters \(t, U, \mu \in \R\) are
\begin{equation}\label{eq:H-general}
  K_{\mathrm{hop}} = \sum_{x \in X} \sum_{i \in I} \sum_{\sigma \in \{\uparrow, \downarrow\}}
    \bigl(c_{x + \delta_i, \sigma}^{\mathsf{T}} c_{x\sigma} + c_{x\sigma}^{\mathsf{T}} c_{x + \delta_i, \sigma}\bigr),
  \qquad
  H = -t K_{\mathrm{hop}} - U D - \mu N.
\end{equation}
At inverse temperature \(\beta > 0\), the unrestricted grand-canonical partition function, thermal expectation, mean electron density per site, equal-time on-site pair correlation function, spatially uniform pair mode density, and uniform pair mode occupation are
\begin{equation}\label{eq:observables}
  Z = \Tr(\ee^{-\beta H}),
  \qquad
  \langle A \rangle = \frac{\Tr(\ee^{-\beta H} A)}{Z},
  \qquad
  \nel = \frac{\langle N \rangle}{\abs{X}},
\end{equation}
\begin{equation}\label{eq:pair-obs}
  G(x, y) = \langle b_x^{\mathsf{T}} b_y \rangle,
  \qquad
  m_L = \frac{1}{\abs{X}^2} \sum_{x, y \in X} G(x, y),
  \qquad
  N_{0, L} = \abs{X} m_L.
\end{equation}
Notice that \(Z\) traces over all \(4^{\abs{X}}\) basis states of \(\mathcal{F}_X\) without projecting onto fixed total particle number or fixed spin polarization. Half filling corresponds to \(\nel = 1\) (one electron per site on average), whereas full filling is \(\nel = 2\).

For our lattice results we specialize to the \(d\)-dimensional periodic tori of arbitrary integer side length \(L = l + 4 \ge 4\) (\(l \in \Nat\)), allowing both odd and even periods:
\begin{itemize}
  \item In \(d = 2\): \(\Lambda_L^{(2)} = (\Z/L\Z)^2\) with \(I = \{1, 2\}\), \(\delta_1 = (1, 0)\), \(\delta_2 = (0, 1)\), volume \(V = L^2\), and periodic \(\ell^\infty\) distance
  \begin{equation}\label{eq:periodic-dist}
    R(z_1, z_2) = \max\bigl(\rad_L(z_1), \rad_L(z_2)\bigr),
    \qquad
    \rad_L(z) = \min\bigl(z \bmod L,\; L - (z \bmod L)\bigr),
  \end{equation}
  where \(z \bmod L \in \{0, \dots, L - 1\}\).
  \item In \(d = 3\): \(\Lambda_L^{(3)} = (\Z/L\Z)^3\) with \(I = \{1, 2, 3\}\), standard basis steps \(\delta_i = e_i\), and volume \(V = L^3\).
\end{itemize}

\subsection{Peierls twists and finite-volume superfluid stiffness}\label{subsec:model-twist}

Fix a coordinate direction \(i \in I\) and define the forward hopping operator for spin \(\sigma\), the diamagnetic operator along axis \(i\), and the real skew-symmetric current operators by
\begin{equation}\label{eq:currents}
  A_{i, \sigma} = t \sum_{x \in X} c_{x + \delta_i, \sigma}^{\mathsf{T}} c_{x\sigma},
  \qquad
  D_i = \sum_{\sigma \in \{\uparrow, \downarrow\}} \bigl(A_{i, \sigma} + A_{i, \sigma}^{\mathsf{T}}\bigr),
\end{equation}
\begin{equation}\label{eq:skew-currents}
  S_{i, \sigma} = A_{i, \sigma}^{\mathsf{T}} - A_{i, \sigma},
  \qquad
  W_{+, i} = S_{i, \uparrow} + S_{i, \downarrow},
  \qquad
  W_{-, i} = S_{i, \uparrow} - S_{i, \downarrow}.
\end{equation}
Embedding real matrices into \(\C^{\mathcal{F}_X \times \mathcal{F}_X}\), define the complex twisted Hamiltonians at single-electron bond phase \(a \in \R\) by
\begin{equation}\label{eq:twisted-H}
  H_{\pm, i}(a) = H + (1 - \cos a) D_i + (\ii \sin a) W_{\pm, i}.
\end{equation}
For a real hopping operator \(B\), set \(\Delta(B, a) = (1 - \ee^{\ii a}) B + (1 - \ee^{-\ii a}) B^{\mathsf{T}}\). Physically, \(H_{+, i}(a)\) multiplies every forward hop along \(e_i\) for \emph{both} spins by \(\ee^{\ii a}\) (and every backward hop by \(\ee^{-\ii a}\)), whereas \(H_{-, i}(a)\) assigns opposite phases \(\ee^{\ii a}\) to spin up and \(\ee^{-\ii a}\) to spin down.

Because an on-site electron pair carries charge two, a total pair twist angle \(\varphi \in \R\) around a torus of period \(L\) assigns half that angle per electron, namely single-electron bond phase \(a = \varphi / (2 L)\). We define the twisted grand potential and the finite-volume pair superfluid stiffness (helicity modulus) along axis \(i\) by
\begin{equation}\label{eq:pair-free-stiff}
  F_i(\varphi) = -\frac{1}{\beta} \log \operatorname{Re} \Tr\bigl(\ee^{-\beta H_{+, i}(\varphi / (2L))}\bigr),
  \qquad
  \Upsilon_{d, L, i} = \frac{L^2}{\abs{X}} \left.\frac{\dd^2}{\dd \varphi^2} F_i(\varphi)\right\vert_{\varphi = 0}.
\end{equation}
Similarly we write \(F_{-, i}(\varphi) = -\beta^{-1}\log\operatorname{Re}\Tr(\ee^{-\beta H_{-, i}(\varphi / (2L))})\) and \(\Upsilon_{-, i} = (L^2/\abs{X}) F_{-, i}''(0)\) for the auxiliary opposite-spin curvature used in Section~\ref{sec:determinant}.

Our first proposition verifies that the Fock-space operators satisfy the exact canonical anticommutation relations and that the finite-volume Peierls response~\eqref{eq:pair-free-stiff} is well defined and matches the physical single-electron phase convention at every positive temperature.

\begin{proposition}[Microscopic fermions and Peierls response]\label{prop:micro}
\leavevmode
\begin{enumerate}
  \item \emph{Canonical anticommutation relations.} For every finite set \(X\), all spins \(\sigma, \tau \in \{\uparrow, \downarrow\}\), and all sites \(x, y \in X\),
  \begin{equation}\label{eq:car}
    c_{x\sigma} c_{y\tau} + c_{y\tau} c_{x\sigma} = 0,
    \qquad
    c_{x\sigma} c_{y\tau}^{\mathsf{T}} + c_{y\tau}^{\mathsf{T}} c_{x\sigma} = \delta_{\sigma\tau}\delta_{xy} I.
  \end{equation}
  \item \emph{Physical Peierls twist law.} For every finite Abelian group \(X\), finite index set \(I\), step map \(\delta : I \to X\), real parameters \(t, U, \mu\), inverse temperature \(\beta > 0\), axis \(i \in I\), and positive integer \(L \ge 1\) (and also at \(L = 0\) under the formal totalized-division convention \(\varphi / 0 = 0\)):
  \begin{itemize}
    \item \(H\) is real symmetric and \(Z = \Tr(\ee^{-\beta H}) > 0\);
    \item for every \(a \in \R\), \(H_{+, i}(a) = H + \Delta(A_{i, \uparrow}, a) + \Delta(A_{i, \downarrow}, a)\) is Hermitian, and the complex matrix exponential trace \(\Tr(\ee^{-\beta H_{+, i}(a)})\) is strictly positive and purely real (\(\operatorname{Im}\Tr(\ee^{-\beta H_{+, i}(a)}) = 0\));
    \item \(F_i(\varphi)\) is differentiable at \(\varphi = 0\) with \(F_i'(0) = 0\), and its derivative \(F_i'\) is differentiable at \(\varphi = 0\).
  \end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For part~(1), toggling distinct sites commutes while changing the parity of preceding sites reverses the product of Jordan--Wigner signs~\eqref{eq:jw-phase}, yielding \(\{f_x, f_y\} = 0\) and \(\{f_x, f_y^{\mathsf{T}}\} = \delta_{xy} I\). Because \(P_\uparrow\) is symmetric, satisfies \(P_\uparrow^2 = I\), and anticommutes with every \(f_x\) and \(f_x^{\mathsf{T}}\), Kronecker-product algebra yields~\eqref{eq:car} for both equal and opposite spins, together with the factorized pair identity
\begin{equation}\label{eq:pair-tensor}
  b_x^{\mathsf{T}} b_y = (f_x^{\mathsf{T}} f_y) \otimes (f_x^{\mathsf{T}} f_y).
\end{equation}
For part~(2), real symmetry of \(H\) yields \(Z = \Tr((\ee^{-\beta H/2})^{\mathsf{T}} \ee^{-\beta H/2}) > 0\). Expanding \(1 - \ee^{\pm \ii a} = (1 - \cos a) \mp \ii \sin a\) identifies \(H_{+, i}(a)\) with the equal-spin Peierls phase modification, while symmetry of \(D_i\) and skew-symmetry of \(W_{+, i}\) give Hermiticity of \(H_{+, i}(a)\). Factoring \(\ee^{-\beta H_{+, i}(a)} = (\ee^{-\beta H_{+, i}(a)/2})^\dagger \ee^{-\beta H_{+, i}(a)/2}\) yields strict positivity and vanishing imaginary part of the trace. Applying Duhamel differentiation to the matrix exponential yields exact first and second derivatives at \(\varphi = 0\); \(F_i'(0) = 0\) follows because \(\Tr(\ee^{-\beta H} W_{+, i}) = 0\) for real symmetric \(H\) and real skew-symmetric \(W_{+, i}\).
\end{proof}

\subsection{Simultaneous finite-temperature pairing theorem}\label{subsec:model-main}

To state our main theorem, fix a scale parameter \(K \ge 10^{25}\) and a dilute chemical-potential coordinate \(\nu > 0\). In terms of the pair-hopping energy scale \(J = 2 t^2 / U\) and the chemical potential \(\mu_d = -U/2 + (\nu - 4 d) J / 2\) from~\eqref{eq:intro-scale}, define
\begin{equation}\label{eq:scales}
  s = \left\lceil \frac{K}{\sqrt{\nu}} \right\rceil,
  \qquad
  \rho_3 = \nu,
  \qquad
  \rho_2 = \nu \log s,
  \qquad
  D_K = 10^{24} + 128 \cdot 256 (K + 1)^2,
\end{equation}
\begin{equation}\label{eq:layer-gamma-res}
  b_3 = 128 s,
  \qquad
  b_2 = 1,
  \qquad
  \gamma = \frac{1}{16{,}000{,}000{,}000\,(\beta J)\,\rho_2},
  \qquad
  \mathcal{R}_{d, L} = 65{,}536\,J L^d 2^{-L}.
\end{equation}
On finite bipartite lattices, \(\mu = -U/2\) yields exact half filling (\(\nel = 1\)) by particle-hole symmetry. Here the per-electron shift \(-2 d J\) in \(\mu_d = -U/2 + (\nu - 4 d) J / 2\) contributes \(+4 d J\) per on-site pair, compensating both the second-order diagonal energy lowering and the bottom of the pair hopping band (each of magnitude \(2 d J\)), so \(\nu > 0\) measures the effective pair chemical potential in units of \(J\).

\begin{theorem}[Finite-temperature pairing order and superfluid stiffness]\label{thm:main}
For every real number \(K \ge 10^{25}\), there exist constants \(c_3 > 0\), \(c_2 > 0\), \(\alpha \in (0, 1)\), and \(\nu_0 > 0\) such that for every \(\nu \in (0, \nu_0]\) one has \(\rho_2 > 0\) and there exists a common hopping threshold \(\varepsilon > 0\) (shared by \(d = 2\) and \(d = 3\)) with the following property: for every \(t > 0\) and \(U > 0\) satisfying \(t / U < \varepsilon\),
\begin{enumerate}
  \item \emph{Simultaneous finite-volume pairing and stiffness bounds.} There exists an integer threshold \(L_0 = L_0(K, \nu, t, U) \ge 4\) (independent of \(\beta\)) such that for every integer side length \(L \ge L_0\) (odd or even) and every inverse temperature \(\beta \in \R\) satisfying
  \begin{equation}\label{eq:temp-window}
    \nu (\beta J) \ge D_K,
  \end{equation}
  the grand-canonical ensembles at \(\mu = \mu_d\) in dimensions \(d = 2, 3\) simultaneously satisfy:
  \begin{enumerate}
    \item[(a)] \emph{Strict dilution away from half filling:}
    \begin{equation}\label{eq:density-bounds}
      \frac{\rho_d}{1{,}600{,}000} \le \nel \le 525{,}000\,\rho_d,
      \qquad
      \nel < \frac{1}{2}
      \qquad (d = 2, 3).
    \end{equation}
    \item[(b)] \emph{Three-dimensional on-site pair ODLRO:} for all \(x, y \in (\Z/L\Z)^3\),
    \begin{equation}\label{eq:odlro-3d}
      G(x, y) \ge c_3 \nu^{3/2},
      \qquad
      m_L \ge c_3 \nu^{3/2}.
    \end{equation}
    \item[(c)] \emph{Two-dimensional algebraic pair correlations:} \(\gamma > 0\), and for all \(x, y \in (\Z/L\Z)^2\) at periodic maximum distance \(r = R(y - x)\),
    \begin{equation}\label{eq:bkt-2d}
      c_2 \nu \,(1 + r)^{-\alpha} \le G(x, y) \le 1{,}200{,}000\,\rho_2\,(1 + r)^{-\gamma}.
    \end{equation}
    \item[(d)] \emph{Two-sided pair helicity modulus along every axis:} for every axis \(i \in \{1, \dots, d\}\),
    \begin{equation}\label{eq:flux-bounds}
      \frac{1}{256 b_d \beta} - \mathcal{R}_{d, L}
      \le \Upsilon_{d, L, i}
      \le C_d J \rho_d,
      \qquad
      C_3 = 160{,}000{,}000,\quad C_2 = 110{,}000{,}000.
    \end{equation}
  \end{enumerate}
  \item \emph{Volume-uniform positive stiffness and two-dimensional occupation limits.} For every fixed finite inverse temperature \(\beta\) satisfying~\eqref{eq:temp-window}, one has \((512 b_d \beta)^{-1} > 0\) (\(d = 2, 3\)), there exists \(L_1 = L_1(K, \nu, t, U, \beta) \ge L_0\) such that for every integer \(L \ge L_1\) and every coordinate axis \(i\),
  \begin{equation}\label{eq:stiff-positive}
    \Upsilon_{3, L, i} \ge \frac{1}{512 b_3 \beta} > 0,
    \qquad
    \Upsilon_{2, L, i} \ge \frac{1}{512 \beta} > 0,
  \end{equation}
  and in two dimensions the uniform pair mode occupation diverges while the condensate density vanishes:
  \begin{equation}\label{eq:occ-limits}
    \lim_{L \to \infty} N_{0, L} = +\infty,
    \qquad
    \lim_{L \to \infty} m_L = 0.
  \end{equation}
\end{enumerate}
Explicit witness constants are given, with \(A = 16(K + 1)\), \(\delta = 2^{-520} / 10^6\), and \(q(B) = 2 \exp(-\delta(2 B + 8))\), by
\begin{equation}\label{eq:explicit-witnesses}
\begin{aligned}
  c_3 &= \min\!\left\{\frac{1}{12{,}800{,}000},\; \frac{1}{17{,}424 A^3}\right\},
  \qquad
  c_2 = \min\!\left\{\frac{1}{12{,}800{,}000},\; \frac{q(192)}{32 A^2}\right\},\\
  \alpha &= 384\delta \in (0, 1).
\end{aligned}
\end{equation}
\end{theorem}

\begin{remark}[Order of limits and scope]\label{rem:scope}
The quantifier order in Theorem~\ref{thm:main} is non-vacuous and preserves strictly positive hopping at fixed attraction throughout the thermodynamic limit: once \(K \ge 10^{25}\) and \(\nu \in (0, \nu_0]\) are chosen, one may fix any \(U > 0\), set \(t = U\varepsilon/2 > 0\), and choose any finite inverse temperature \(\beta \ge D_K / (\nu J)\) (for instance \(\beta = 2 D_K / (\nu J)\)); all bounds~\eqref{eq:density-bounds}--\eqref{eq:occ-limits} then hold as \(L \to \infty\) across both odd and even side lengths. Notice that the upper-bound exponent \(\gamma \le [16{,}000{,}000{,}000\,D_K \log s]^{-1}\) in~\eqref{eq:bkt-2d} vanishes as \(\nu \downarrow 0\) at fixed \(K\), ensuring consistency \(\gamma < \alpha\) across the entire temperature window~\eqref{eq:temp-window} for small \(\nu_0\). Note also two deliberate limitations of Theorem~\ref{thm:main}: first, the stiffness lower bounds~\eqref{eq:stiff-positive} scale as \(\beta^{-1}\) (diminishing as \(\beta \to \infty\)) rather than \(c J \rho_d\), so no zero-temperature stiffness lower bound is inferred; second, the theorem certifies a low-temperature BKT-type phase in two dimensions in the sense of two-sided algebraic bounds, diverging \(N_{0, L}\) with vanishing \(m_L\), and positive stiffness, without proving a sharp critical temperature, uniqueness of the transition, exact exponents, or the universal jump \(2/\pi\).
\end{remark}

\section{Electronic Energy and Density Control}\label{sec:electronic}

Before constructing the spacetime determinant ensemble for long-range lower bounds, we establish the microscopic electronic energy, entropy, density, short-distance coherence, and two-dimensional upper-decay estimates directly on the full \(4^V\)-dimensional Fock space. Throughout this section we set \(\lambda = t / U\), \(J = 2 t^2 / U\), and \(\mu = \mu_d = -U/2 + (\nu - 4 d) J / 2\) on a simple translation-invariant torus of dimension \(d \in \{2, 3\}\) and side length \(L \ge 4\).

\subsection{Suppression of unpaired electrons and square completion}\label{subsec:elec-square}

At each site \(x \in \Lambda_L\), define the unpaired-electron projection
\begin{equation}\label{eq:unpaired}
  M_x = n_{x\uparrow} + n_{x\downarrow} - 2 d_x,
  \qquad
  d_x = n_{x\uparrow} n_{x\downarrow} = b_x^{\mathsf{T}} b_x,
  \qquad
  M = \sum_{x \in \Lambda_L} M_x.
\end{equation}
Since \(N - 2 D = M\), the Hamiltonian~\eqref{eq:H-general} at \(\mu = \mu_d\) decomposes identically as
\begin{equation}\label{eq:H-decomp}
  H = \frac{U}{2} M - t K_{\mathrm{hop}} + \frac{(4 d - \nu) J}{2} N.
\end{equation}
Breaking an on-site pair costs an energy of order \(U\), whereas pair motion occurs on the scale \(J = 2 t^2 / U\). To bound single occupancy uniformly down to arbitrarily low temperatures, assume the strong-coupling low-temperature conditions
\begin{equation}\label{eq:cold-cond}
  t > 0, \qquad U > 0, \qquad 0 \le \nu \le 4 d, \qquad 512(d + 1) t \le U, \qquad \beta J \ge 1,
\end{equation}
under which \(E = -\mu_d \ge U/2\). Let \(C = c_{x\sigma}(1 - n_{x, -\sigma})\) annihilate an unpaired electron at site \(x\). Then \([H, C] = W - E C\), where \(W = -t [K_{\mathrm{hop}}, C]\) is a linear combination of commutators of hopping terms incident on site \(x\) with the projected annihilator \(C\) (so \([N, W] = -W\)). Decomposing the thermal expectation in the eigenbasis of \(H\) with spectral cutoff \(U / 4\) separates transitions with energy drop at least \(U / 4\) (suppressed by \(\ee^{-\beta U / 4}\)) from complementary transitions (controlled by \((U / 4)^{-2} \langle W^{\mathsf{T}} W \rangle\) since \(E - U/4 \ge U/4\)), giving
\begin{equation}\label{eq:unpaired-spectral}
  \langle C^{\mathsf{T}} C \rangle \le \ee^{-\beta U / 4} + \frac{16}{U^2} \langle W^{\mathsf{T}} W \rangle.
\end{equation}
Because \(W\) retains an annihilator at an occupied source site, its thermal second moment is at most \((16 d t)^2 \nel\). Meanwhile, an elementary pair-addition lower bound gives \(\nel \ge \frac{1}{2}\exp(-8{,}192(d + 1)^2 \beta J)\), which absorbs \(\ee^{-\beta U / 4}\) uniformly for all \(\beta\) satisfying~\eqref{eq:cold-cond}. Setting \(a_d = 16 + 96 d\), we obtain
\begin{equation}\label{eq:elec-suppression}
  \langle M_x \rangle \le (a_d \lambda)^2 \nel,
  \qquad
  t \abs{\langle c_{x\sigma}^{\mathsf{T}} c_{y\sigma} \rangle} \le a_d J \nel \quad (x \ne y),
  \qquad
  \frac{\nel}{4} \le G(x, x) \le \frac{\nel}{2},
\end{equation}
together with \(0 \le G(x, y) \le \nel / 2\) for all \(x, y\), where nonnegativity \(G(x, y) \ge 0\) follows from spin-space reflection positivity of the Gibbs operator \(\ee^{-\beta H}\) in the spin-factorized representation~\eqref{eq:pair-tensor} (for all \(U \ge 0\) and \(\beta \ge 0\)).

Next, for each undirected nearest-neighbor bond \(\{x, y\}\) let \(T_{xy}\) denote its hopping sum over both spins and both orientations, set \(T_x = \sum_{y \sim x} T_{xy}\), and define the pair Dirichlet-plus-repulsion operator
\begin{equation}\label{eq:pair-dirichlet}
  P = \sum_{\{x, y\}} \Bigl[(b_x - b_y)^{\mathsf{T}}(b_x - b_y) + 2 d_x d_y\Bigr],
  \qquad
  p = \frac{\langle P \rangle}{V}.
\end{equation}
Because \(M_x\) obeys the parity-shift identity \(M_x T_x + T_x M_x = T_x\) (equivalently, \(\{2 M_x - I, T_x\} = 0\)) together with \(M_x^2 = M_x\), completing the square at each site gives the operator identity
\begin{equation}\label{eq:square-comp}
  \frac{U}{2} M - t K_{\mathrm{hop}}
  = \frac{U}{2} \sum_{x \in \Lambda_L} (M_x - \lambda T_x)^{\mathsf{T}}(M_x - \lambda T_x)
    - \frac{J}{4} \sum_{x \in \Lambda_L} T_x^2.
\end{equation}
Expanding \(T_x^2\) produces two classes of terms: diagonal edge squares \(T_{xy}^2\) (where the opposite-spin cross terms generate pair transfer and spin exchange, the latter dominated directly by unpaired occupation, while the same-spin squares produce the density products contributing to the nearest-neighbor repulsion \(2 d_x d_y\) in \(P\)) and off-diagonal pairs \(T_{xy} T_{xz}\) (\(y \ne z\)), which alter occupation parity at the outer endpoints \(y, z\) and therefore incur a factor of \(\lambda\) from~\eqref{eq:elec-suppression}. Summing over the translation-invariant torus establishes the electronic energy lower bound.

\begin{proposition}[Square-completion energy lower bound]\label{prop:square}
Under~\eqref{eq:cold-cond}, the thermal energy of the attractive Fermi--Hubbard Hamiltonian at \(\mu = \mu_d\) obeys
\begin{equation}\label{eq:elec-lower}
  \langle H \rangle
  \ge J \Bigl(\langle P \rangle - \bigl(\tfrac{\nu}{2} + 8 (2 d)^2 a_d \lambda\bigr) \langle N \rangle\Bigr).
\end{equation}
\end{proposition}

\subsection{Reference pressure and pair-energy budget}\label{subsec:elec-pressure}

To convert Proposition~\ref{prop:square} into a sharp upper bound on the pair Dirichlet energy \(p\) without losing the dilute density scale to the full \(4^V\) entropy, we introduce a reference operator whose partition function scales strictly with the dilute density. Put \(P_0 = P - 2 \sum_{\{x, y\}} d_x d_y\) and \(\tau = 1 / \nu\). For \(z \in [1, \tau]\), define
\begin{equation}\label{eq:ref-op}
  R(z) = \tau (P_0 + M) + z D,
  \qquad
  Z_R(z) = \Tr\bigl(\ee^{-R(z)}\bigr).
\end{equation}
Changing basis from the spin-separated ordering~\eqref{eq:fermion-ops} to a site-grouped ordering with fermionic permutation signs renders the pair annihilators \(q_x\) entrywise nonnegative and makes \(-R(z)\) a Metzler matrix (nonnegative off-diagonal entries). Writing \(B = \tau \Delta - z I\) for the one-particle discrete-Laplacian generator on \(\Lambda_L\), a direct commutator calculation yields
\begin{equation}\label{eq:duhamel-comm}
  (B q)_x + [-R(z), q_x] = \tau (n_{x\uparrow} + n_{x\downarrow}) \sum_{y \sim x} q_y \ge 0
\end{equation}
entry by entry. Integrating a Duhamel comparison along \([0, 1]\) and bounding the row sums of \(\ee^B\) gives \(\langle D \rangle_{R(z)} \le 2 \Tr(\ee^B)\). Integrating \(-\partial_z \log Z_R(z) = \langle D \rangle_{R(z)}\) downward from the independent-site upper bound at \(z = \tau\) to \(z = 1\), and evaluating the finite-torus Fourier heat kernel for \(L \ge \sqrt{\tau} = \sqrt{1/\nu}\), gives
\begin{equation}\label{eq:ref-log}
  \log Z_R(1) \le \frac{1{,}027 V}{\tau} = 1{,}027\,\nu V.
\end{equation}
Combining~\eqref{eq:ref-log} with the Gibbs variational inequality \(\beta \langle H \rangle - \beta F \le \log Z_R(1) + \langle R(1) \rangle\), Proposition~\ref{prop:square}, and the vacuum trial bound \(F \le 0\) yields the pair-energy budget.

\begin{proposition}[Free-energy lower bound and pair-energy budget]\label{prop:budget}
Suppose \(t > 0\), \(U > 0\), \(0 < \nu \le 10^{-6}\), \(t / U \le \nu / 400{,}000\), \(\beta J \ge 1\), \(\nu(\beta J) \ge 2\), and \(L \ge \sqrt{1/\nu}\) (in particular, these imply~\eqref{eq:cold-cond} and \(32(2 d)^2 a_d \lambda \le \nu\)). Then the zero-twist grand potential \(F = F_i(0)\) and the pair energy per site \(p = \langle P \rangle / V\) satisfy
\begin{equation}\label{eq:free-energy-budget}
  \frac{\beta F}{V} \ge \beta J \left(\frac{p}{2} - 2 \nu \nel\right) - 1{,}027\,\nu,
  \qquad
  p \le 4 \nu \nel + 1{,}027\,\nu^2.
\end{equation}
\end{proposition}

\subsection{Two-sided density bounds and short-distance coherence}\label{subsec:elec-density}

The density upper bound follows from a finite-box discrete Poincar\'e estimate applied to~\eqref{eq:free-energy-budget}. For a cubic box \(Q_w\) of side \(w \le L\), annihilate a pair inside \(Q_w\) and decompose according to whether another pair occupies \(Q_w\): if a remaining pair sits at \(z \in Q_w\), then \(d_z b_z = 0\) supplies a zero at \(z\), while the zero-remaining-pair sector carries at most one pair in \(Q_w\) (contributing at most \(4 w^{-d}\) to \(\nel\)). Reflecting \(Q_w\) to a periodic box of side \(2 w\) and expanding in discrete Fourier modes gives
\begin{equation}\label{eq:box-poincare}
  \nel \le 4 w^{-d} + 4 R_d(2 w)(2 w)^d p,
  \qquad
  R_d(m) = \frac{4}{m^d} \sum_{k \in (\Z/m\Z)^d \setminus \{0\}}
    \left(\sum_{i = 1}^d \abs{\ee^{2\pi\ii k_i / m} - 1}^2\right)^{-1},
\end{equation}
with explicit Green-function bounds \(R_2(m) \le 4(1 + \log m)\) and \(R_3(m) \le 24\). Under the hypotheses of Proposition~\ref{prop:budget} together with \(8{,}192\,\rho_d \le 1\), choosing \(w \in \{1, \dots, L\}\) with \(1/65{,}536 \le \rho_d w^d \le 1/8{,}192\) and inserting \(p \le 4 \nu \nel + 1{,}027 \nu^2\) absorbs the linear \(\nel\) term on the right and yields \(\nel \le 525{,}000\,\rho_d\). Independently, the coarse budget \(p \le 5 \nu\) under the same smallness assumptions with \(w = 4\) directly yields \(\nel < 1/2\).

For the matching density lower bound, we construct a paired trial vector \(v\) supported on doubly occupied subsets \(Y \subset \Lambda_L\) with site-ordered amplitudes proportional to
\begin{equation}\label{eq:trial-vector}
  a^{\abs{Y}/2} \prod_{\substack{x, y \in Y \\ x \ne y}} f(x, y),
  \qquad
  a = \frac{\rho_d}{100{,}000},
\end{equation}
where \(f(x, y) = 1\) for \(x \ne y\) in \(d = 3\), and in \(d = 2\) we use the regularized logarithmic Jastrow profile \(f(x, y) = H_{\min(q, R(y - x))} / H_q\) with \(q = \lceil \nu^{-1/4} \rceil\) and \(H_k = \sum_{j = 0}^{k - 1} (2 j + 1)^{-1}\) (and \(f(x, x) = 0\) in both dimensions). Exact insertion ratios show that \(v\) has pair density at least \(a/2\) and pair Dirichlet-plus-repulsion energy \(\langle P \rangle_v / V \le 1{,}584 a^2 \nu / \rho_d\).

Because \(v\) has zero unpaired occupancy, its bare kinetic energy vanishes; to capture the second-order pair hopping \(J = 2 t^2 / U\) inside the full electronic Hamiltonian~\eqref{eq:H-general}, we dress \(v\) unitarily to \(v_\lambda = \ee^{\lambda S} v\) using the skew-symmetric generator \(S = \frac{1}{2} \sum_x [M_x, T_x]\). On any paired vector \(v\), one verifies the exact algebraic identities \(S v = K_{\mathrm{hop}} v\), \(M K_{\mathrm{hop}} v = 2 K_{\mathrm{hop}} v\), and \(\langle K_{\mathrm{hop}}^2 + 2 P \rangle_v = 4 d \langle N \rangle_v\). Taylor-expanding the expectations of \(M\), \(K_{\mathrm{hop}}\), and \(N\) in \(v_\lambda\) to orders \(\lambda^3\), \(\lambda^2\), and \(\lambda\), respectively, and bounding the local nested commutators uniformly in \(V\) and \(\beta\) gives
\begin{equation}\label{eq:dressed-trial}
  F \le J \Bigl(\langle P - \nu D \rangle_v + 10^9 V \lambda\Bigr) \le -\frac{J V \nu \rho_d}{400{,}000}
\end{equation}
once \(\lambda \le \nu^2 / 10^{15}\). Comparing~\eqref{eq:dressed-trial} with Proposition~\ref{prop:budget} and using \(\nu(\beta J) \ge 10^9\) to absorb the reference entropy term \(1{,}027\nu\) yields \(\nel \ge \rho_d / 1{,}600{,}000\) and hence \(p \le 1{,}700{,}000{,}000\,\nu \nel\).

Finally, by translation invariance and symmetry of \(G\), \(\langle (b_x - b_y)^{\mathsf{T}}(b_x - b_y) \rangle = 2 G(x, x) - 2 G(x, y)\). Applying the triangle inequality for the thermal root-mean-square norm along a shortest coordinate path of \(\ell^\infty\) radius \(r\) bounds this squared difference by \(d^2 r^2 p \le 9 r^2 (1{,}700{,}000{,}000\,\nu \nel)\). Together with \(G(x, x) \ge \nel / 4\) from~\eqref{eq:elec-suppression}, this guarantees local pair coherence across coincident and nearest-neighbor sites.

\begin{proposition}[Two-sided density and short-distance pair coherence]\label{prop:density-coherence}
Suppose \(K \ge 4\), \(0 < \nu \le 10^{-11}\), \((K + 1)^2 \nu \le 1\), \(0 < t/U \le \nu^2 / 10^{15}\), \(\nu(\beta J) \ge 10^{24}\), and \(L \ge \sqrt{1/\nu}\). Then in both dimensions \(d = 2, 3\):
\begin{equation}\label{eq:prop-density}
  \frac{\rho_d}{1{,}600{,}000} \le \nel \le 525{,}000\,\rho_d,
  \qquad
  \nel < \frac{1}{2},
\end{equation}
and for every pair of sites \(x, y \in \Lambda_L^{(d)}\) at periodic \(\ell^\infty\) distance \(r\) satisfying \(10^{11} r^2 \nu \le 1\) (in particular whenever \(x = y\) or \(x \sim y\)),
\begin{equation}\label{eq:short-coherence}
  G(x, y) \ge \frac{\nel}{8} \ge \frac{\rho_d}{12{,}800{,}000}.
\end{equation}
\end{proposition}

\subsection{Two-dimensional power-law upper bounds}\label{subsec:elec-upper}

In two dimensions we establish two complementary finite-volume power-law upper bounds by complex occupation-field conjugation~\cite{mcbryan1977,komaTasaki1992}. First, for \emph{any} parameters \(t \ge 0\), \(\beta \ge 0\), and arbitrary \(U, \mu \in \R\), conjugating \(H\) by \(\exp(\sum_z v(z) (n_{z\uparrow} + n_{z\downarrow}))\) with a radial harmonic shell profile centered at \(x\) produces a finite-volume Koma--Tasaki bound with exponent \(\eta_{\mathrm{KT}} = [32(1 + \beta t)]^{-1}\):
\begin{equation}\label{eq:kt-all-temp}
  G(x, y) \le \bigl(1 + R(y - x)\bigr)^{-1 / (32(1 + \beta t))}.
\end{equation}
Splitting the spatial sum in \(m_L = L^{-4}\sum_{x, y} G(x, y)\) at any fixed cutoff radius \(k\) yields \(m_L \le (2 k + 1)^2 / L^2 + (1 + k)^{-\eta_{\mathrm{KT}}}\). Since \(G(x, y) \ge 0\) for all \(U \ge 0\) and \(\beta \ge 0\) by spin-space reflection positivity, sending \(L \to \infty\) and then \(k \to \infty\) proves \(\lim_{L \to \infty} m_L = 0\) at every fixed \(t, U, \beta \ge 0\) and every \(\mu \in \R\).

To obtain the sharper dilute-prefactor upper bound~\eqref{eq:bkt-2d} with the pair-hopping scale \(J = 2 t^2 / U\) in the exponent, set \(W = \lceil K / \sqrt{\nu} \rceil^4 + 4\) (so \(\nu^2 W \ge 1\)). For \(r = R(y - x) \le 4 W\), the density upper bound \(G(x, y) \le \nel / 2 \le 300{,}000\,\rho_2\) suffices directly once the factor \(\ee^1 \le 4\) absorbs the short-distance power factor. For \(r > 4 W\), we average both endpoints over common translates in a box \(Q\) of side \(W\), project onto local pair numbers in \(Q\) to obtain \(\langle (\sum_{z \in Q} d_z)^2 \rangle^{1/2} \le 10^5 \rho_2 W^2\), and apply complex conjugation with a box-smoothed annular potential \(v\) whose endpoint difference is \(v(x + s) - v(y + s) = -u (H_{r - 2W} - H_{2W})\) (yielding the pair conjugation exponent \(h = 2(v(x + s) - v(y + s)) = -2 u (H_{r - 2W} - H_{2W})\)) with \(u = [4{,}000{,}000{,}000\,(\beta J)\rho_2]^{-1}\). Swapping the modes of a translated box with auxiliary vacuum modes and completing the square locally controls the inhomogeneous kinetic energy of the modified Gibbs state, keeping the total Dirichlet cost bounded by \(3{,}200{,}000{,}000\,(\beta J)\rho_2 u^2 H_{r - 2W} \le u H_{r - 2W}\). Using \(\log(1 + r) \le 4 H_{r - 2W}\) and \(2 u H_{2W} \le 1\) gives the following result.

\begin{proposition}[Two-dimensional power-law upper bounds]\label{prop:upper-2d}
\leavevmode
\begin{enumerate}
  \item For all \(t \ge 0\), \(\beta \ge 0\), \(U, \mu \in \R\), and \(L \ge 4\), the two-dimensional pair correlation obeys~\eqref{eq:kt-all-temp}; when \(U \ge 0\), \(\lim_{L \to \infty} m_L = 0\).
  \item Under the hypotheses of Proposition~\ref{prop:density-coherence} in \(d = 2\), one has \(\gamma = [16{,}000{,}000{,}000\,(\beta J)\rho_2]^{-1} > 0\), and for every \(x, y \in \Lambda_L^{(2)}\),
  \begin{equation}\label{eq:upper-2d-dilute}
    G(x, y) \le 1{,}200{,}000\,\rho_2\,\bigl(1 + R(y - x)\bigr)^{-\gamma}.
  \end{equation}
\end{enumerate}
\end{proposition}

\section{Opposite-Spin Decay and the Spacetime Determinant Ensemble}\label{sec:determinant}

The upper bounds of Section~\ref{sec:electronic} rely on operator inequalities and variational principles. Establishing the lower bounds on long-range pair correlations and superfluid stiffness requires a positive probabilistic representation of the exact two-spin fermionic trace. In this section we prove the exponential decay of the opposite-spin twist response, construct a single real determinant-square ensemble realizing both \(G(x, y)\) and \(\Upsilon_{+, i} - \Upsilon_{-, i}\), develop the matched-interval inverse and singular-exterior Schur-complement calculus, and establish the local probabilistic tests supplying reinsertable paths.

\subsection{Kubo representation and exponential decay of opposite-spin response}\label{subsec:det-spin}

Differentiating \(F_{\pm, i}(\varphi)\) twice at \(\varphi = 0\) using the Duhamel formula yields the exact finite-volume Kubo representation for both equal-spin (\(\Upsilon_{+, i} = \Upsilon_{d, L, i}\)) and opposite-spin (\(\Upsilon_{-, i}\)) curvatures along any coordinate axis \(i\):
\begin{equation}\label{eq:kubo}
  \Upsilon_{\pm, i}
  = \frac{1}{4 V} \left(\langle D_i \rangle
    + \frac{\beta}{Z} \int_0^1
      \Tr\bigl(\ee^{-u\beta H} W_{\pm, i} \ee^{-(1 - u)\beta H} W_{\pm, i}\bigr)\,\dd u\right),
\end{equation}
where the factor \(1/4\) comes from the squared single-electron twist share \((1/2)^2\). Because \(H\) is real symmetric and \(W_{\pm, i}\) is real skew-symmetric, the integral in~\eqref{eq:kubo} is nonpositive: comparing \(\Tr(\ee^{-\beta H + u W_{\pm, i}})\) with \(\Tr(\ee^{-\beta H})\) via a reflection trace inequality shows that \(u = 0\) maximizes the trace, so its second derivative is nonpositive. This immediately gives the diamagnetic upper bound \(\Upsilon_{+, i} \le \langle D_i \rangle / (4 V)\). Combining this with the hopping bound in~\eqref{eq:elec-suppression} and the density upper bound~\eqref{eq:prop-density} establishes the upper stiffness bounds in~\eqref{eq:flux-bounds}:
\begin{equation}\label{eq:stiff-upper}
  \Upsilon_{3, L, i} \le 160{,}000{,}000\,J \nu,
  \qquad
  \Upsilon_{2, L, i} \le 110{,}000{,}000\,J \rho_2.
\end{equation}

Subtracting \(\Upsilon_{-, i}\) from \(\Upsilon_{+, i}\) cancels the diamagnetic term \(\langle D_i \rangle\) and leaves only the spin-up/spin-down cross correlation:
\begin{equation}\label{eq:stiff-diff}
  \Upsilon_{+, i} - \Upsilon_{-, i}
  = \frac{\beta}{V Z} \int_0^1
    \Tr\bigl(\ee^{-u\beta H} S_{i, \uparrow} \ee^{-(1 - u)\beta H} S_{i, \downarrow}\bigr)\,\dd u.
\end{equation}
To extract a lower bound on \(\Upsilon_{+, i}\) from~\eqref{eq:stiff-diff}, we show that \(\abs{\Upsilon_{-, i}}\) is exponentially small in the side length \(L\). Physically, an opposite-spin twist couples to spin current; because breaking an on-site pair incurs an energy cost of order \(U\), spin-imbalance propagation is suppressed exponentially over space.

\begin{proposition}[Exponential decay of opposite-spin stiffness]\label{prop:spin-decay}
On a periodic torus of side \(L \ge 4\) in dimension \(d \in \{2, 3\}\), whenever \(t > 0\), \(U > 0\), \(\mu \le -U/2\), \(\beta > 0\), and \(1{,}024 d t \le U\), every coordinate axis \(i\) obeys
\begin{equation}\label{eq:spin-decay}
  \abs{\Upsilon_{-, i}} \le 65{,}536\,J L^d 2^{-L}.
\end{equation}
\end{proposition}

\begin{proof}[Proof outline]
By discrete gauge invariance, adding a lattice gradient to the Peierls field leaves the free energy unchanged. Polarizing the quadratic form defining \(\Upsilon_{-, i}\) concentrates the two uniform opposite-spin fields onto two parallel codimension-1 seams separated by \(\lfloor L/2 \rfloor\) lattice spacings, each carrying total weight \(V\); because the two seams share no bonds, their mixed diamagnetic contribution vanishes identically. In the remaining two-seam spin-current correlation, we first apply the exact spin Ward identity arising from the commutation of the global spin-raising generator \(\sum_x c_{x\uparrow}^\dagger c_{x\downarrow}\) with \(H\): setting \(J^z_{xy} = c_{x\uparrow}^\dagger c_{y\uparrow} - c_{x\downarrow}^\dagger c_{y\downarrow}\) and \(R_{xy} = c_{x\uparrow}^\dagger c_{y\downarrow}\), one has
\[
  \Tr\bigl(\ee^{-s\beta H} J^z_{zw} \ee^{-(1 - s)\beta H} J^z_{xy}\bigr)
  = 2\,\Tr\bigl(\ee^{-s\beta H} R_{wz}^{\mathsf{T}} \ee^{-(1 - s)\beta H} R_{xy}\bigr).
\]
Whereas an individual spin-preserving hop \(J^z_{xy}\) produces opposite local imbalance shifts at its endpoints, the Ward-transformed insertions \(R_{xy}\) and \(R_{wz}^{\mathsf{T}}\) create two same-sign spin-imbalance sources and two corresponding sinks, supplying the \(\abs{W} = 2\) open-insertion hypothesis below. We now discretize \(\ee^{-\beta H}\) by \((I - h H)^n\) with \(h = \beta / n\) (on sufficiently fine even meshes \(n\)) and orient vertical spacetime segments by the local spin imbalance \(n_{x\uparrow} - n_{x\downarrow}\) (with opposite orientations for spin-up and spin-down hops). On nonzero histories, joining the two transformed seam insertions produces uniquely continuable directed spin-imbalance lines. Fixing a partial line specification and summing all complementary transitions with their signs leaves projections \(P\) that constrain \(m\) sites to single occupancy with a \emph{fixed definite spin orientation} (\(\uparrow\) or \(\downarrow\)) at each constrained site. Removing one fixed-spin electron at a time defines an isometry on the constrained space that deletes incident constrained hops and yields \(\Tr(\ee^{-\beta P H P} P) \le \ee^{\beta \mu m} Z\) (fixing the spin orientation at each site is essential, as summing over both orientations would introduce an extra factor \(2^m\)). For closed edge specifications (with empty tips) on sufficiently fine even meshes, iterating this trace compression bounds the summed weight by \(32 Z \ee^{-h U n_v / 4} (4 h t)^{n_h}\) for \(n_v\) vertical and \(n_h\) horizontal specified steps; open insertions are handled by a weighted continuation argument, yielding in the continuum limit a decay factor \(2^{\abs{W}} \exp[-\abs{W}(D + (\beta U / 8)\min(s, 1 - s))]\) at spatial weight \(D\) and fractional imaginary-time separation \(s \in (0, 1)\). Attaching a spatial weight of slope \(\log 2\) per bond gives weighted seam separation \(D_* = (L/2 - 3)\log 2\), whence \(\ee^{-2 D_*} = 64 \cdot 2^{-L}\), proving~\eqref{eq:spin-decay}.
\end{proof}

\subsection{Pinned real determinant ensemble}\label{subsec:det-ensemble}

To represent both \(G(x, y)\) and \(\Upsilon_{+, i} - \Upsilon_{-, i}\) simultaneously inside a single real determinant-square ensemble without breaking spin-exchange symmetry, we introduce a pinned imaginary-time expansion of \(n\) steps. At each step \(k \in \{1, \dots, n\}\), a record \(T\) chooses either a \emph{free step} with weight \(1 - a V\) or a \emph{pinned step} specifying one site \(x \in \Lambda_L\) and one occupation bit \(b \in \{0, 1\}\) with weight \(a = \beta U / (2 n)\). Let \(p(T) = \prod_{k=1}^n w(T_k)\). Whenever \(U > 0\), \(\beta > 0\), and \(n > \beta U V / 2\), all record weights \(p(T)\) are strictly positive (and \(p(T) \ge 0\) holds whenever \(U \ge 0\), \(\beta > 0\), and \(n \ge \beta U V / 2\)).

Acting on the single-spin Fock space \(\R^{\Omega_{\Lambda_L}}\), a pin \((x, b)\) applies the occupation projection \(f_x^{\mathsf{T}} f_x\) if \(b = 1\) and \(I - f_x^{\mathsf{T}} f_x\) if \(b = 0\). A free step applies an ordered product, visiting each oriented nearest-neighbor hop \((x \to y)\) and each site \(x\) once, of the elementary gates
\begin{equation}\label{eq:free-gates}
  I + \frac{\beta t}{n} f_y^{\mathsf{T}} f_x,
  \qquad
  I + \frac{\beta(\mu + U/2)}{n} f_x^{\mathsf{T}} f_x.
\end{equation}
Let \(B_T\) denote the time-ordered product of these single-spin matrices along record \(T\). Applying the \emph{same} record \(T\) to both spin species generates the two-spin operator \(B_T \otimes B_T\). In a single step, summing the two-spin pin operators over all sites and bits gives \(V I - N + 2 D\), so multiplying by \(a = \beta U / (2 n)\) and adding the free step cancels the scalar offset and the \(U/2\) shift in~\eqref{eq:free-gates}, leaving \(I - (\beta/n) H + O(n^{-2})\).

For axis \(i\), define the tangent trace \(\dot T_0\) by differentiating \(T_0 = \Tr(B_T)\) along the oriented hops parallel to \(e_i\): each forward hop gate along \(e_i\) contributes derivative \(-(t/n) f_{x+e_i}^{\mathsf{T}} f_x\) and each backward hop gate contributes \(+(t/n) f_x^{\mathsf{T}} f_{x+e_i}\). Set
\begin{equation}\label{eq:Zn-Pn}
  Z_n = \sum_T p(T) T_0^2,
  \qquad
  P_n(x, y) = \sum_T p(T) \bigl[\Tr(B_T f_x^{\mathsf{T}} f_y)\bigr]^2.
\end{equation}
For \(U > 0\), \(\beta > 0\), and \(n > \beta U V / 2\), every summand in \(Z_n\), \(P_n(x, y)\), and \(\sum_T p(T) \dot T_0^2\) is a nonnegative real square weighted by \(p(T) > 0\); note that while all three sums share the base record weights \(p(T)\), passing to expectations under the closed measure \(p(T) T_0^2 / Z_n\) drops singular records \(T_0 = 0\).

Each single-spin gate has the elementary one-particle bilinear form \(a_j I + b_j f_{x_j}^{\mathsf{T}} f_{y_j}\), which acts as a rank-one modification of a single spacetime row. Padding the list of gates with an initial identity and one identity after each step defines an enlarged time circle with antiperiodic shift \(S\) (carrying a minus sign across the wrap link). Let \(F = (I - S) \otimes I\) on time-space indices, and form the real spacetime matrix \(M_T\) by replacing row \((j, y_j)\) of \(F\) with \(a_j F_{(j, y_j), :} + b_j e_{(j, x_j)}^{\mathsf{T}}\) at each gate \(j\). Expanding the time-ordered canonical anticommutation trace yields the exact determinant identity
\begin{equation}\label{eq:det-identity}
  T_0 = \Tr(B_T) = \det M_T,
  \qquad
  \Tr(B_T f_x^{\mathsf{T}} f_y) = \adj(M_T)_{(0, x), (0, y)}.
\end{equation}

\begin{proposition}[Simultaneous spacetime determinant limits]\label{prop:det-limit}
At every fixed finite torus \(\Lambda_L\), arbitrary real parameters \(t, U, \mu \in \R\), inverse temperature \(\beta > 0\), and coordinate axis \(i\), as the time discretization \(n \to \infty\),
\begin{equation}\label{eq:det-limits}
  Z_n \to Z,
  \qquad
  \frac{P_n(x, y)}{Z_n} \to G(x, y),
  \qquad
  \frac{\beta}{V Z_n} \sum_T p(T) \dot T_0^2 \to \Upsilon_{+, i} - \Upsilon_{-, i}.
\end{equation}
\end{proposition}

Two structural facts connect~\eqref{eq:det-identity}--\eqref{eq:det-limits} to the subsequent lower bounds (for \(U > 0\), \(\beta > 0\), and sufficiently fine meshes \(n > \beta U V / 2\)):
\begin{itemize}
  \item \emph{Pin-entrance correction and endpoint translation for open lines.} Our comparison opens a pair line at the first gate row of a step rather than at the padded initial identity. Shifting the cofactor back to the preceding identity can be obstructed either when the first free gate's designated site coincides with \(y\), or by an empty pin at \(y\). We first apply a common lattice translation to both endpoints \(x, y\) so that \(y\) avoids the designated first-gate site (preserving \(y - x\) and \(G(x, y)\) by translation invariance); thereafter, toggling an obstructing empty pin at \(y\) preserves \(p(T)\) and modifies only a row already replaced in the cofactor, costing at most a factor of \(2\) in the opened sum.
  \item \emph{Singular records in the response lower bound.} Define the logarithmic score \(s(T) = \dot T_0 / T_0\) when \(T_0 \ne 0\) and \(s(T) = 0\) when \(T_0 = 0\). For every nonsingular record, \(s(T) = \tr(M_T^{-1} \dot M_T)\). Although singular records with \(T_0 = 0\) can have \(\dot T_0 \ne 0\), omitting them only reduces the numerator whenever \(p(T) \ge 0\):
  \begin{equation}\label{eq:singular-drop}
    \sum_T p(T) T_0^2 s(T)^2 \le \sum_T p(T) \dot T_0^2.
  \end{equation}
  We set \(W(T) = \beta s(T) / L\) for the winding comparison in Section~\ref{sec:stiffness}.
\end{itemize}

\subsection{Matched-interval inverses and exterior Schur complements}\label{subsec:det-schur}

On a fixed fine mesh, consecutive pins at a site \(x\) at gate times \(l < h\) delimit columns \((l, h]\) of the spacetime matrix \(M_T\). Retaining the rows strictly between \(l\) and \(h\), together with row \(l\) if the first pin is empty and row \(h\) if the second pin is occupied, allows us to decompose the interior matrix \(A\) into a direct sum of \emph{bare (unperturbed) interval cores} plus the residual free-gate perturbations (chemical-potential diagonal gates and remaining hopping gates, including both inter-block hops and reverse-oriented intrablock hops). For the bare cores (before adding chemical-potential or residual hopping perturbations):
\begin{itemize}
  \item an unchanged bit (\(0 \to 0\) or \(1 \to 1\)) forms a square bare \emph{quiet} core of determinant \(\pm 1\), whose inverse entries are all bounded in magnitude by \(1\) (note that in the full perturbed matrix \(M_T\), chemical-potential gates multiply full quiet intervals by factors \(1 + \beta(\mu + U/2)/n\), which are accounted for in the static action \(C_0\) below);
  \item an occupation increase \(0 \to 1\) has one \emph{excess} row, whereas a decrease \(1 \to 0\) has a \emph{shortage} of one row.
\end{itemize}
Pairing an excess interval with a shortage interval across the excess-to-shortage oriented hops between them places a nonnegative hopping block \(C \ge 0\) in the upper-right corner of the unshifted block matrix \(T = \bigl(\begin{smallmatrix} I - S_0 & C \\ 0 & I - S_0 \end{smallmatrix}\bigr)\), where \(S_0\) is the forward shift without wrap and \(P = (I - S_0)^{-1}\) has upper-triangular entries \(P_{ab} = \mathbf{1}_{a \le b}\). Moving the extra excess row into the final shortage row replaces that row by \(-e_{\mathrm{first, left}}^{\mathsf{T}}\), yielding the matched-move core \(T_*\) illustrated in Figure~\ref{fig:mechanism}(a). Writing \(q = \sum_{a, b} C_{a b} > 0\), the rank-one update formula gives
\begin{equation}\label{eq:tile-inv}
  \det T_* = q,
  \qquad
  (T_*^{-1})_{\mathrm{right}, \mathrm{left}} = q^{-1} \mathbf{1}\mathbf{1}^{\mathsf{T}}.
\end{equation}
For all internal columns (every column except the final right column), the same-side inverse entries satisfy \(\abs{(T_*^{-1})_{ab}} \le 1\). In the internal reverse (left-right, final right column excluded) block, the rank-one correction subtracts two partial sums in \([0, q]\), so every internal reverse entry obeys \(\abs{(T_*^{-1})_{ab}} \le 1\) in both regimes required by our proof:
\begin{enumerate}
  \item \emph{Ordinary moves} with \(q \le 1\), where \(q = (\beta t / n)\) times the number of common globally free steps overlapping the two pin intervals;
  \item \emph{Single-link forced moves} where \(C\) is supported on a single entry of arbitrary strength \(a > 0\), for which the entire \emph{internal} reverse block (excluding the final right column) vanishes identically.
\end{enumerate}
The restriction to one large inverse block \((T_*^{-1})_{\mathrm{right, left}}\) dictates the local separation test: during a common free step, an ordinary hop from the excess side of one move to the shortage side of a \emph{different} move is forbidden, while excess-to-shortage hops within each matched pair are absorbed into \(C\) (leaving reverse-oriented intrablock hops in the perturbation).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.96cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries] at (0.05,5.42) {(a)};
\node[anchor=west,font=\fontsize{7.4pt}{8.6pt}\selectfont\bfseries,text=black]
  at (0.68,5.25) {Matched-interval spacetime block \(T_*\)};

\draw[subgray,->,line width=0.65pt] (0.50,1.45) -- (0.50,4.55);
\node[rotate=90,anchor=south,font=\scriptsize,text=subgray] at (0.42,3.00) {Imaginary time};

\draw[pairink,line width=1.1pt] (1.35,1.65) -- (1.35,4.45);
\draw[pairink,fill=white,line width=0.9pt] (1.35,1.65) circle (2.3pt);
\fill[pairink] (1.35,4.45) circle (2.3pt);
\node[anchor=north,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=pairink] at (1.35,1.45) {\(x\ (0 \to 1)\)};
\node[anchor=south,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=pairink] at (1.35,4.56) {Excess row};

\draw[warmaccent,line width=1.1pt] (3.45,1.65) -- (3.45,4.45);
\fill[warmaccent] (3.45,1.65) circle (2.3pt);
\draw[warmaccent,fill=white,line width=0.9pt] (3.45,4.45) circle (2.3pt);
\node[anchor=north,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=warmaccent] at (3.45,1.45) {\(y\ (1 \to 0)\)};
\node[anchor=south,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=warmaccent] at (3.45,4.56) {Shortage row};

\foreach \y in {2.25,2.80,3.35,3.90} {
  \draw[black,->,line width=0.72pt] (1.46,\y) -- (3.34,\y);
}
\node[anchor=south,font=\fontsize{6.3pt}{7.3pt}\selectfont,fill=white,inner sep=1.0pt]
  at (2.40,3.44) {Hops \(C \ge 0\)};
\node[anchor=north,font=\fontsize{6.2pt}{7.2pt}\selectfont,fill=white,inner sep=1.0pt]
  at (2.40,2.16) {\(q = \sum C_{ab} > 0\)};

\node[anchor=south,font=\fontsize{6.8pt}{7.8pt}\selectfont\bfseries] at (6.30,4.56)
  {Inverse \(T_*^{-1}\) (internal)};
\draw[black,fill=white,line width=0.65pt] (5.00,3.35) rectangle (6.30,4.45);
\node[font=\fontsize{6.6pt}{7.6pt}\selectfont] at (5.65,3.90) {\(\abs{\cdot} \le 1\)};
\draw[black,fill=warmfill!55,line width=0.65pt] (6.30,3.35) rectangle (7.60,4.45);
\node[font=\fontsize{6.3pt}{7.4pt}\selectfont,align=center,text=warmaccent] at (6.95,3.90)
  {\(\abs{\cdot} \le 1\)\\[-0.5pt](\(0\): \(1\)-link)};
\draw[pairink,fill=pairfill,line width=0.85pt] (5.00,2.25) rectangle (6.30,3.35);
\node[font=\fontsize{6.7pt}{7.7pt}\selectfont\bfseries,text=pairink] at (5.65,2.80) {\(q^{-1}\mathbf{1}\mathbf{1}^{\mathsf{T}}\)};
\draw[black,fill=white,line width=0.65pt] (6.30,2.25) rectangle (7.60,3.35);
\node[font=\fontsize{6.6pt}{7.6pt}\selectfont] at (6.95,2.80) {\(\abs{\cdot} \le 1\)};

\node[anchor=east,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=pairink] at (4.93,3.90) {L};
\node[anchor=east,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=warmaccent] at (4.93,2.80) {R};
\node[anchor=north,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=pairink] at (5.65,2.18) {L};
\node[anchor=north,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=warmaccent] at (6.95,2.18) {R};

\node[anchor=north,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=subgray,align=center] at (6.30,1.76)
  {\(\det T_* = q\);\\[-0.5pt]\(1\)-link \(a \to \infty\) forces row};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.45,5.42) {(b)};
\node[anchor=west,font=\fontsize{7.4pt}{8.6pt}\selectfont\bfseries,text=black]
  at (9.08,5.25) {Planar-stack foliation for \(3\mathrm{D}\) stiffness};

\foreach \k/\yoff/\lbl in {0/1.65/{Plane \(\ell = 1\)}, 1/2.68/{Plane \(\ell = 2\)}, 2/3.80/{Plane \(\ell = M\)}} {
  \begin{scope}[shift={(9.05,\yoff)}]
    \fill[pairfill!75] (0.0,0.0) -- (3.70,0.0) -- (4.50,0.68) -- (0.80,0.68) -- cycle;
    \draw[pairink,line width=0.8pt] (0.0,0.0) -- (3.70,0.0) -- (4.50,0.68) -- (0.80,0.68) -- cycle;
    \foreach \gx in {0.925,1.85,2.775} {
      \draw[pairink!45,line width=0.45pt] (\gx,0.0) -- (\gx+0.80,0.68);
    }
    \draw[pairink!45,line width=0.45pt] (0.40,0.34) -- (4.10,0.34);
    \draw[warmaccent,densely dashed,line width=0.95pt] (2.30,0.0) -- (3.10,0.68);
    \draw[warmaccent,->,line width=0.95pt] (1.88,0.34) -- (3.28,0.34);
    \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=black] at (4.60,0.34) {\lbl};
  \end{scope}
}

\node[font=\footnotesize,text=subgray] at (11.30,3.58) {\(\vdots\)};

\draw[black,->,line width=0.7pt] (9.15,1.32) -- (11.55,1.32);
\node[anchor=west,font=\scriptsize] at (11.62,1.32) {Tested axis \(i\)};

\node[anchor=north,font=\fontsize{6.4pt}{7.8pt}\selectfont,text=pairink,align=center]
  at (12.15,1.12)
  {\(M = \lfloor L / (4w) \rfloor\) planes,\quad \(V \le M b_3 L^2\)\\[1pt]
   \(\E_c\bigl[(a_j + \sum_{\ell=1}^M C_\ell)^2\bigr] \ge M q(8)/32\)};
\end{tikzpicture}
\caption{Spacetime block inversion and multi-plane variance stacking. (a)~Pairing an excess (\(0 \to 1\)) and a shortage (\(1 \to 0\)) pin interval through their hopping block \(C \ge 0\) concentrates the inverse growth \(q^{-1}\) strictly into the shortage-excess block \((T_*^{-1})_{\mathrm{R},\mathrm{L}}\), leaving all other internal entries (excluding the final right column) bounded by \(1\) whenever \(q \le 1\) or \(C\) has a single nonzero link (for which the internal reverse block vanishes identically, enabling the forced-row limit \(a \to \infty\)). (b)~In three dimensions, indexing \(M = \lfloor L/(4w) \rfloor\) parallel planes of coarse cells along one axis orthogonal to the tested axis \(i\) factorizes the closed binomial current sum at fixed exterior data and label list; centering each plane's seam crossing \(C_\ell\) eliminates cross-plane terms and sums the planar winding variances linearly in \(M\).}
\label{fig:mechanism}
\end{figure}

Now set \(Y = (U/t)^{1/100}\), \(D_0 = 2 d + 1\), and \(x = \beta U / (2 n)\). Inside a tested spacetime region of at most \(m\) sites, exchange duration \(E\) (physical time multiplied by \(J\)), and at most \(k\) moving blocks with ordinary move weights in \([Y^{-102}, 12 Y^{-99}]\), write the one-color static and two-hop return action over quiet intervals \(z\) (having free-step set \(I_z\)) as
\begin{equation}\label{eq:C0-action}
  C_0 = \frac{\beta}{n}(\mu + U/2) \sum_{z \text{ full}} \abs{I_z}
    + \frac{(\beta t / n)^2}{2}
      \sum_{\substack{z \text{ empty},\; z' \text{ full} \\ x_z \sim x_{z'}}} \abs{I_z \cap I_{z'}}^2.
\end{equation}
Splitting \(M\) and a locally modified matrix \(M'\) into interior and exterior blocks \(\bigl(\begin{smallmatrix} A & B \\ C & D \end{smallmatrix}\bigr)\) and \(\bigl(\begin{smallmatrix} A' & B' \\ C' & D \end{smallmatrix}\bigr)\) with Schur complements \(L_A = C A^{-1} B\) and exterior inverse \(G_e = (D - L_A)^{-1}\) gives the local comparison machinery.

\begin{proposition}[Log-determinant expansion and singular-exterior Schur ratio]\label{prop:schur}
Assume \(0 \le \nu \le 1\), \(\mu = \mu_d\), and \(Y \ge 48 D_0\), and consider a valid, regular, isolated tiling of the tested region on a fine mesh whose gap scale \(L_g\) and overlap scale \(h\) obey \(2 Y \le x L_g \le 3 Y\), \(Y^{-1} \le (h + 1) x \le 2 Y^{-1}\), and \(h + 1 \le L_g\), and whose piece footprints \(F_z\) (the free-step/site pairs covered by piece \(z\)) satisfy the spread and footprint bounds \(\abs{\bigcup_z F_z} \le m \abs{S}\) over the observed step set \(S\) (of exchange duration \(\operatorname{duration}(S) \le E\)) together with \(\abs{F_z} \le 4 L_g\) for every piece \(z\). Then the interior matrix \(A\) is nonsingular and obeys
\begin{equation}\label{eq:log-det}
  \Bigl\lvert \log \abs{\det A} - \sum_{\mathrm{moves}} \log q - C_0 \Bigr\rvert
  \le I(k) := \frac{96 D_0 k}{Y^{48}} + \frac{576 D_0^3 m E}{Y^{98}} + m E D_0 \frac{\beta U}{2 n}.
\end{equation}
Whenever \(M\), \(A\), and \(A'\) are nonsingular (allowing both \(D\) and \(M'\) to be singular),
\begin{equation}\label{eq:schur-ratio}
  \frac{(\det M')^2}{(\det M)^2}
  = \frac{(\det A')^2}{(\det A)^2} \bigl(\det[I + (L_A - L_{A'}) G_e]\bigr)^2.
\end{equation}
\end{proposition}

To force chosen subsets of rows and columns (used to open a pair correlation line or to hold unused endpoints fixed during weight factorization), we insert a single designated link of weight \(a \ge 1\) in each forced block, divide \(\det\) by \(a\) per forced row, and send \(a \to \infty\) at fixed mesh; because the internal reverse block of a single-link core vanishes uniformly in \(a\), the algebraic determinant limit and permutation invariance of the squared determinant hold at fixed mesh. To obtain uniform error control for the exterior factor in~\eqref{eq:schur-ratio}, we require admissible local rewiring with clear cuts, localized forced positions, compatible clocks, visible boundary observations, bounded link lengths \(D\), occupied-step count at most \(L_g\), rewired track-size bounds \(\abs{\mathrm{track}(s_j)} + \abs{\mathrm{track}(d_j)} \le 4 L_g\), coarse time-band count \(M_*\) obeying \(1 \le \beta J / M_* \le Y\), and a buffer of unmodified intervals of depth at least \(300\) around the changed region. Every trace cycle of \((L_A - L_{A'}) G_e\) must cross this buffer; taking the geometric mean of a buffer-distance weight and a spatial-decay weight \(b^{10 r}\) (\(256 \le b\), \(b^{D + 8} \le Y\)) bounds the \emph{single-color} log-determinant difference \(\abs{\log\abs{\det[I + (L_A - L_{A'}) G_e]}}\) by \(\abs{\mathcal{B}} / (2 Y^{800})\) over the exposed boundary labels \(\mathcal{B}\) (and hence doubles to \(\abs{\mathcal{B}} / Y^{800}\) for the squared determinant ratio), depending only on the maximum individual link length rather than the global volume.

\subsection{Local probabilistic tests and reinsertion bridges}\label{subsec:det-prob}

All probabilistic bounds on the finite mesh are stated under the unnormalized nonnegative measure \(p(T) T_0^2\) (for \(U > 0\), \(\beta > 0\), and fine meshes) relative to \(Z\) (plus \(o(1)\) as \(n \to \infty\)) and converted to \(Z_n\) via \(Z_n \to Z > 0\). Controlling macroscopic paths requires \emph{joint} failure bounds across arbitrarily many separated regions, not merely marginal bounds:
\begin{enumerate}
  \item \emph{Pin-reading windows.} Assume \(\mu \le -U/2\), \(k \ge 1\), \(v \ge 0\), and \(2{,}048 d^2 k t \le U\). Observing a contiguous time window \(S\) of exchange duration \(E\) on \(j\) sites (with boundary step count \(\abs{\partial S}\)) while summing external variables with their signs compares the electronic pin process on sufficiently fine compatible even meshes to a reference law \(\mathbb{P}_z\) conditional on each two-spin occupation history \(z\): across observed time steps the reference draws are independent, with a single categorical draw at each step \(i \in S\) selecting no mark with probability \((1 + j x)^{-1}\) and the mark \((a, z_{i-1, \uparrow}(a))\) at each observed site \(a\) with probability \(x (1 + j x)^{-1}\) (\(x = \beta U / (2 n)\)). Writing \(m(z) = \#\{i \in S : z_{i-1} \ne z_i\}\) for the step-change count and \(h(z) = (2 n)^{-1}\sum_{i \in S} (\#\mathrm{odd}(z_{i-1}) + \#\mathrm{odd}(z_i))\) for the odd-occupancy time weight, for any test function \(0 \le f \le 1\) obeying the uniform history-dependent reference bound
  \[
    \sum_R f(R)^2\,\mathbb{P}_z(R)
    \le \bigl[v k^{m(z)} \ee^{(\beta U / 8) h(z)}\bigr]^2
    \qquad \text{for every occupation history } z,
  \]
  the unnormalized electronic sum is at most
  \begin{equation}\label{eq:window-tax}
    2 Z v \, 4^j \exp\bigl((4 + 32{,}768 d^3 k^2) j E\bigr) (4 \cdot 4^j)^{\abs{\partial S}} + \epsilon.
  \end{equation}
  Partitioning the window into bins, we bound probabilistically the event that any bin undergoes four or more electron changes (or exhibits boundary-proximal changes, long pin gaps, or squared-gap clock irregularities). On the complementary good event where every bin has strictly fewer than four changes, at least one spin changes at most once per bin and therefore reads all pin values faithfully, certifying stationary or single-move bins: for any prescribed failure rate \(\eta_{\mathrm{fail}} > 0\), choosing the bin subdivision and coupling threshold \(t/U < \xi\) depending on \(\eta_{\mathrm{fail}}\) prior to taking the fine-mesh limit bounds the joint failure mass across \(l\) separated regions by \(Z \eta_{\mathrm{fail}}^l + o(1)\).
  \item \emph{Separated exceptional inverse contacts.} Assuming \(Y \ge 1{,}024\), \(\abs{\mu + U/2} \le t\), \(512 d t Y^{16} \le U\), and \(128 M_* \log Y \le \beta U\) on compatible even meshes, average \(\abs{M_T^{-1}}\) over pairs of coarse time bands (setting equal-time entries to zero while normalizing by all time pairs), and declare a pair at space-time distance \(r\) exceptional whenever this average satisfies \(\ge 2 Y^{40 - r} (1 + r)^{-8}\). Greedily selecting representatives in decreasing order of \(r\) with separation radii \(8(1 + r)\) covers all exceptional pairs by radii \(9(1 + r)\). A diagonally dominant determinant-minor expansion combined with an electronic space-time weight of slope \(16 \log Y\) bounds the unnormalized mass of any specified representative family \(P\) by \(3 Z \prod_{p \in P} Y^{-7 - 14 r_p}\); incorporating the small-determinant cut \(\abs{T_0} < q_*\) into the full gate-observation criterion raises the prefactor to \(4 Z\).
  \item \emph{Exponential box-occupation moments.} Set \(w = 16 s\) with \(0 < \nu \le 10^{-6}\), \(4 w \le L\), \(\nu w^2 \ge 10^{50}\), and \(\nu(\beta J) \ge 10^{24}\), and take \(t/U\) below a threshold \(\varepsilon_{\mathrm{box}}(\nu, s) > 0\) enforcing in particular \((4 s)^d (1{,}000 t / U)^2 \le 1/2\) together with the local width and deformation-cost bounds. For any union \(S\) of separated disjoint translated boxes of side \(4 w\) with admissible dilute profiles at \(\mu = \mu_d\), an iterated midpoint-reflection matrix inequality
  \begin{equation}\label{eq:midpoint}
    \Tr(\ee^D \ee^A) \le \max\!\bigl\{\Tr \ee^A,\; \Tr \ee^{A + m D},\; \Tr \ee^{\operatorname{sym}(\ee^D A \ee^{-D}) + m D}\bigr\}
  \end{equation}
  (for real symmetric \(A\), real diagonal \(D\), and positive even integer \(m\)) combined with local versions of the energy and pressure bounds of Section~\ref{sec:electronic} proves
  \begin{equation}\label{eq:box-moments}
    \langle \ee^{N_S} \rangle \le \ee^{10^{11} \rho_d \abs{S}},
    \qquad
    \langle \ee^{-N_S} \rangle \le \ee^{-10^{-18} \rho_d \abs{S}}.
  \end{equation}
  Under the additional pin-reading coupling bound \(2{,}048 d^2 \exp(60 / (\rho_d / 10^{20})) t \le U\), comparing the entrance electronic number with pin readings across a sufficiently short reading bin (with faithful stamp copying) certifies both a minimum population \(\rho_d (4 w)^d / 10^{20}\) and a maximum cap \(10^{12} \rho_d (4 w)^d\) across separated boxes: for a common choice of tail (either all shortage failures or all excess failures across the specified boxes), the joint failure mass is at most \(8 Z \ee^{-\rho_d \abs{S} / 10^{20}}\).
  \item \emph{Path erasure and reinsertion bridges.} Following occupied intervals between two cut faces identifies disjoint paths. Flipping their connecting pins is a weight-preserving involution that erases the paths and replaces their endpoints by forced links; Proposition~\ref{prop:schur} compares the original squared determinant to the erased one multiplied by the free-walk subprobabilities \(P_u(0) = \ee^{-2 d u}\) and \(P_u(\pm e_i) = u \ee^{-2 d u}\) per bin of exchange length \(u\). Bounding multi-annihilation endpoint insertions via~\eqref{eq:box-moments} gives an exponential moment bound for background contacts and excursions. Choosing \(0 < v \le 1/8\) and bridge width \(\sigma = v w\), two successive intervals of exchange duration in \([2 \sigma^2, 4 \sigma^2]\) (flanked by smoothing buffers of exchange duration \emph{at least} \(w^2\), all fitting inside \(8 w^2\)) admit tilted random-walk bridges that avoid the background with high probability under prepared backgrounds, endpoint clearance, load bounds, geometric reachability, and faithful time sampling. In \(d = 2\), avoiding the logarithmic divergence of return probabilities requires a multiscale repeated-return test across \(2 m\) geometric scales (\(\ee^{4 m} \le \sigma \le \ee^{5 m}\)), supplying a denominator \(D_* \ge c m\) that absorbs the planar Green-function growth. Summing over at least \(\sigma^d / 2\) admissible midpoints for closed bridges versus fixing both midpoints for an opened bridge yields the two-sided raw bridge mass scales (for a geometry-dependent constant \(p_{\mathrm{tube}} > 0\))
  \begin{equation}\label{eq:bridge-scales}
    \frac{p_{\mathrm{tube}}^2}{2 \sigma^d} \le M_{\mathrm{closed}} \le \frac{8^d}{\sigma^d},
    \qquad
    \frac{p_{\mathrm{tube}}^2}{\sigma^{2 d}} \le M_{\mathrm{opened}} \le \frac{8^{2 d}}{\sigma^{2 d}},
  \end{equation}
  whose relative factor \(\sigma^{-d}\) sets the scaling of the correlation lower bounds in Section~\ref{sec:currents} (while the allocatable closed weight passed to label splitting in Section~\ref{subsec:curr-factor} incurs an additional factor \(1/2\), giving \(\ee^{\nu\Theta} p_{\mathrm{tube}}^2 / 4\)).
\end{enumerate}

Finally, grouping sites into coarse cells of width \(4 w\) (absorbing the remainder into the last cell on each axis), let \(M_{\mathrm{arr}} = \rho_d (4 w)^d / (2 \cdot 10^{20})\) be the short-arrival floor and let \(\kappa\) denote the neighborhood-population ratio bounding nearby starts by \(\kappa M_{\mathrm{arr}}\). Thinning short arrivals to a target count \(H\) per cell with upper cap \(\lceil (8\kappa + 2) H \rceil\), and running a monotone fixed-point endpoint classification (iteratively erasing passing rows with both endpoints in the surviving set until stabilization), ensures two decisive properties: first, every reinserted admissible assignment reproduces the exact same erased record and classification, preventing double-counting across classes; second, on every \emph{accepted, nonsingular output} record, every cell lying outside \emph{both} output exceptional sets retains at least \(H\) usable short arrivals whose registered starts continue uniquely to their terminal sites. Controlling the exceptional cells probabilistically (together with the clock-exclusion bound in the gauged stiffness ensemble) yields a retained nonsingular closed mass
\begin{equation}\label{eq:retained-mass}
  Z_c \ge \frac{Z_n}{2}.
\end{equation}

\section{Integer-Current Comparison and Pairing Lower Bounds}\label{sec:currents}

We now convert the accepted electronic records of Section~\ref{sec:determinant} into constrained integer-current sums while keeping the exact electronic weights intact, and derive both the three-dimensional ODLRO lower bound~\eqref{eq:odlro-3d} and the two-dimensional algebraic lower bound and uniform-mode divergence~\eqref{eq:bkt-2d}, \eqref{eq:occ-limits}.

\subsection{Exact electronic weight factorization and labeled assignments}\label{subsec:curr-factor}

Fix the exterior conditioning data (clock, face counts, inverse test outcomes, erased background, and surviving endpoint sets). Let \(I\) index the mobile starting points, \(r\) be a bijection from \(I\) to the mobile ends, and \(l_i\) encode the end and opening option of index \(i\) (with at most one index opened). For any subset \(S \subset I\), let \(D_S\) denote the leading squared-determinant coefficient obtained by reinserting the paths of \(S\) and forcing the unused endpoints in \(I \setminus S\).

In a bin of exchange duration \(u\), the exact increment of the \emph{coarse gas action} associated with the squared determinant weight upon adding a single path at \(x\) is \((\nu - 2 d) u - 2 u \sum_{z \sim x} \mathbf{1}_{z\text{ occupied}}\) (whose comparison against the microscopic determinant ratio incorporates movement weights, background terms, and a timing discrepancy bounded by \(12\eta\) per move). Incorporating this coarse single-path weight and the normalized fine-time weights into individual factors \(W_i\), and defining pairwise interaction factors \(Q_{ij} = 0\) on forbidden collisions and \(Q_{ij} = \exp(-2\sum_b u_b \mathbf{1}_{x_{ib} \sim x_{jb}})\) otherwise, we define the residual log-interaction \(V(S)\) on admissible configurations by subtracting \(\sum_{i \in S} \log W_i + \sum_{i < j \in S} \log Q_{ij}\) from \(\log D_S\). This yields the exact factorization
\begin{equation}\label{eq:exact-factor}
  D_I = D_\varnothing \prod_{i \in I} W_i \prod_{i < j} Q_{ij} \,\exp\!\bigl(V(I) - V(\varnothing)\bigr).
\end{equation}
Crucially,~\eqref{eq:exact-factor} is an exact algebraic identity: no approximation error per particle is ever exponentiated across the volume.

Using Proposition~\ref{prop:schur}, first differences of \(V\) are bounded by a small constant \(c\) and local mixed differences by \(2 c\). For distant indices in opened configurations, define the opening-shortcut metric
\begin{equation}\label{eq:shortcut-metric}
  d_*(x, y) = \min\!\bigl\{d(x, y),\; d(x, \{p_0, p_1\}) + d(y, \{p_0, p_1\})\bigr\},
\end{equation}
which permits paths through the two opening locations \(p_0, p_1\) (distinct from the compressed subadditive metric used in Section~\ref{subsec:stiff-assembly} for multiscale probability decay). Whenever \(d_*(x, y) > D_*\), the exterior inverse variation bounds the mixed difference by \(Y^{-800} b^{-(d_*(x, y) - D_*)}\) (\(b^{16} = Y\)). Sampling an independent candidate path for every pair \((i, l)\) from its one-body mass \(K_{i, l}\), we mark and freeze any pair \((i, j)\) for which \emph{some allowed pair of candidate choices} creates a nontrivial interaction (not solely the realized \(Q_{ij} \ne 1\)), and also freeze the supporting indices of each expanded interaction term. Under disjoint incidence neighborhoods, bounded interaction risk times degree, and \(\epsilon \le 1/2\), freezing \(k\) pairwise noninteracting indices pinned by candidate conflicts costs at most \((2 \ee^{2c} \epsilon)^k\). Telescoping \(V(I) - V(\varnothing)\) into increments \(g_e\) bounded by summable numbers \(a_e\) (\(\abs{g_e} \le a_e\)) via the positive decomposition
\begin{equation}\label{eq:pos-decomp}
  \ee^{g_e} = \ee^{-a_e} + \bigl(\ee^{g_e} - \ee^{-a_e}\bigr)
\end{equation}
introduces separate expansion flags whose joint activation on any subset \(J\) obeys the independent bound \(\le \prod_{e \in J} 2 a_e\) (each active flag contributes a relative factor \(1 - \ee^{-a_e - g_e} \le 2 a_e\), irrespective of conflict risk). Conditioning on the frozen indices and their chosen labels (enforced by zeroing inconsistent one-body factors inside \(\prod_{i \in I} K_{i, l_i}\) before summing over the remaining endpoint bijections) expresses the entire electronic sum as a nonnegative mixture of products \(\prod_{i \in I} K_{i, l_i}\) with identical exterior coefficients for the closed and two opened sums.

Rescaling the opened one-body weights by \(\sigma^d\) to match~\eqref{eq:bridge-scales} gives rescaled opened sums \(O_0, O_1\). Using the allocatable closed bridge floor \(\ee^{\nu\Theta} p_{\mathrm{tube}}^2 / 4\) (where \(\Theta\) is the exchange duration of the two bridge halves) and dividing out the common exponential factor \(\ee^{\nu\Theta}\) leaves a strictly positive allocation ratio \(\eta_* > 0\) depending only on the geometry. Each mobile index splits its weight among four label types:
\begin{itemize}
  \item a \emph{private} label requesting a specific endpoint;
  \item a \emph{cell} label requesting any endpoint in its target coarse cell;
  \item a \emph{reserve} label of color \(z \in \{0, 1\}\) requesting the designated source cell \(p_z\) when closed and \(p_{1 - z}\) when opened;
  \item an \emph{edge} label \(e\) selecting either its first or second coarse-cell endpoint according to a binary choice bit.
\end{itemize}
Holding the exterior data and label list \(a\) fixed, let \(N_e\) count the edge labels assigned to directed coarse edge \(e\), let \(t_e \in \{0, \dots, N_e\}\) count how many choose its head, and let \(D_a\) be the surplus demand when all edge labels choose their tail. Grouping endpoints by coarse cell reproduces the closed weight \emph{exactly} as a constrained binomial integer-current sum, while providing a \emph{lower comparison (subsum)} for the opened sums (since the allocated opened label mass obeys \(\le K_i^{\mathrm{opened}}\) and designating one reserve of the chosen color prevents an unwanted factor proportional to the number of paths):
\begin{equation}\label{eq:binomial-currents}
  W_a \sum_{\substack{0 \le t_e \le N_e \\ \partial t = D_a - \Delta}} \prod_e \binom{N_e}{t_e},
  \qquad
  \Delta = 0 \text{ (closed)} \quad \text{or} \quad \Delta = \delta_{p_z} - \delta_{p_{1 - z}} \text{ (opened)},
\end{equation}
where \(W_a \ge 0\) absorbs private matchings, cell-internal permutations, and unused label weights. Drawing labels at a fixed matching yields two joint weighted-event bounds: on \(l\) cells each having at least \(H\) usable arrivals, the weighted mass with fewer than \(B\) cell labels at each is at most \(\exp(l(B - \eta_* H / 2))\) times the total weight; and on \(l\) edges whose endpoints have at least \(B\) cell labels, the joint weighted mass with \(\min(t_e, N_e - t_e) < k + m\) on all \(l\) edges is bounded using \([2\exp(k + m - \eta_* B / 2)]^l\).

\subsection{Three-dimensional off-diagonal long-range order}\label{subsec:curr-3d}

In three dimensions, include all ordered pairs of coarse cells within periodic \(\ell^\infty\) distance three as coarse edges. To compare the closed sector \(\Delta = 0\) with the opened sectors \(\Delta = \pm (\delta_{p_1} - \delta_{p_0})\), we construct a random family of lattice paths connecting \(0\) to any target cell \((w_*, v_2, v_3)\) (after lattice symmetries, \(0 \le w_* \le L_{\mathrm{cell}} / 2\) and \(\abs{v_i} \le w_*\)). When the two microscopic endpoints fall in the same coarse cell (\(w_* = 0\)), we use the trivial zero-length coarse path. For \(w_* > 0\), set the transverse coordinates at longitudinal step \(j\) to
\begin{equation}\label{eq:3d-random-path}
  \left\lfloor \frac{v_i j}{w_*}
    + \sum_{r < \min(j, w_* - j)} \sum_{\ell = 0}^{w_*}
      16^{-\ell} U_{\ell, \lfloor r / 16^\ell \rfloor}^i \right\rfloor
  \qquad (i = 2, 3),
\end{equation}
with independent uniform integers \(U_{\ell, m}^i \in \{0, \dots, 8^\ell - 1\}\). Because the random displacement depends on the folded coordinate \(\tau(j) = \min(j, w_* - j)\), the reflected steps \(j\) and \(w_* - j\) use identical random increments. We therefore reveal the two reflected halves simultaneously via the folded sum \(F(j) + F(w_* - j)\) for \(0 \le j \le \lfloor w_* / 2 \rfloor\); along increasing folded times, each gap of order \(16^\ell\) supplies a fresh independent block spanning \(64^\ell\) distinct transverse pairs \((U^2, U^3)\), so the conditional overlap probability sums over scales as \(\sum_\ell 32 \cdot 16^\ell / 64^\ell < \infty\) (with a factor \(2\) from pairing the two halves). Expanding the exponential moment in increments yields a universal constant \(\epsilon_* > 0\) such that for the tail-set images \(A, A'\) of two independent draws,
\begin{equation}\label{eq:3d-overlap}
  \E\exp\!\left(\epsilon_* \sum_{x \in A,\; y \in A'} 2^{-\lfloor d_\infty(x, y) / 32 \rfloor}\right) \le 2.
\end{equation}

Lifting a two-dimensional slice through the two endpoints using~\eqref{eq:3d-random-path}, we puncture unavailable edges or edges too close to capacity \(0\) or \(N_e\). Whenever neither endpoint \(p_0, p_1\) lies inside a punctured hole and every obstructing connected component \(P\) satisfies the separation criterion \(d(x, a) > 4 \abs{P}\) for all \(x \in P\) and each endpoint \(a \in \{p_0, p_1\}\), subtracting the rotated gradient of a local primitive detours the path around \(P\), yielding a simple unit integer flow \(p\) with \(\abs{p_e} \le 1\) connecting \(p_0\) to \(p_1\); failure of this sufficient criterion requires either an endpoint inside a hole or an obstructing component violating \(d(x, a) > 4 \abs{P}\) near an endpoint, both of which are suppressed by the sparse joint witness bounds of Sections~\ref{subsec:det-prob} and~\ref{subsec:curr-factor}.

Now compare two successful insertions \(w = t + p = t' + p'\) sharing the same opened current \(w\), and set \(z = t - p' = t' - p\) in the opposite opened sector. Writing \(B(t) = \prod_e \binom{N_e}{t_e}\), all binomial factors cancel away from the inspected edge intersection \(J_{\mathrm{both}}\), while on \(J_{\mathrm{both}}\) the capacity margin keeps the log-binomial curvature bounded by \(\epsilon\), giving \(B(t) B(t') \le B(w) B(z) \ee^{3\epsilon\abs{J_{\mathrm{both}}}}\). Reconstructing the pair from \(z\) requires recording two bits per edge in the exceptional key intersection \(J_{\mathrm{keys}}\), producing the combined collision weight \(4^{\abs{J_{\mathrm{keys}}}} \ee^{3\epsilon\abs{J_{\mathrm{both}}}}\); feeding the random-path overlap constant \(B_0 = 2\) from~\eqref{eq:3d-overlap} into the witness-averaged second-moment estimate yields the weighted reverse-sector collision bound \(H(\text{collision charge}) \le H_0 B_0\), where \(H_0 = 16 Z_{\mathrm{retained}}\) in the retained ensemble below (giving total reverse-sector collision mass at most \(32 Z_{\mathrm{retained}}\)).

If \(O_0 > Z_c\) the desired lower bound holds immediately. Otherwise, omitting lists lacking adequate reserves costs at most \(Z_c / 4\), and omitting lists whose reverse opened mass exceeds \(8\) times their closed mass costs at most \(Z_c / 8\), for a combined discarded closed mass of at most \(3 Z_c / 8\) (leaving at least \(1/2\) of the closed mass retained). Applying Cauchy--Schwarz on the retained lists with reverse cost factor \(16\) and overlap bound \(2\) gives \(2(1 + 16 \cdot 2)^2 = 2{,}178\), whence
\begin{equation}\label{eq:3d-second-moment}
  Z_c \le 2{,}178\,(O_1 + O_0).
\end{equation}
Translating both endpoints to avoid the designated first-gate site (Section~\ref{subsec:det-ensemble}) and combining~\eqref{eq:3d-second-moment} with the retained closed mass~\eqref{eq:retained-mass}, the factor-\(2\) pin-entrance correction, the bridge rescaling \(\sigma^{-3}\), and transpose symmetry \(G(x, y) = G(y, x)\) as the fine mesh \(n \to \infty\) produces \(G(x, y) \ge [2{,}178 \cdot 2 \cdot 2 \cdot 2\,\sigma^3]^{-1} = (17{,}424 \sigma^3)^{-1}\) at every nonadjacent pair of sites. Since \(\sigma \le 16(K + 1)/\sqrt{\nu} = A / \sqrt{\nu}\), uniting this bound with the short-distance bound~\eqref{eq:short-coherence} establishes three-dimensional ODLRO.

\begin{proposition}[Three-dimensional on-site pair ODLRO]\label{prop:odlro-3d}
For every \(K \ge 10^{25}\) and \(c_3 = \min\{1/12{,}800{,}000,\; 1/(17{,}424 A^3)\}\) (\(A = 16(K + 1)\)), there exist \(\nu_0 > 0\) and, for each \(\nu \in (0, \nu_0]\), constants \(\varepsilon > 0\) and \(L_0 \ge 4\) such that for all \(t, U > 0\) with \(t/U < \varepsilon\), all \(L \ge L_0\), and all \(\beta\) satisfying \(\nu(\beta J) \ge D_K\), the three-dimensional ensemble at \(\mu = \mu_3\) obeys
\begin{equation}\label{eq:prop-3d}
  G(x, y) \ge c_3 \nu^{3/2} \quad \forall x, y \in \Lambda_L^{(3)},
  \qquad
  m_L \ge c_3 \nu^{3/2}.
\end{equation}
\end{proposition}

\subsection{Two-dimensional algebraic decay and uniform-mode scaling}\label{subsec:curr-2d}

In two dimensions we keep only the two positive coordinate coarse edges per cell, so~\eqref{eq:binomial-currents} is a genuine planar integer-current sum. Passing from finite binomial weights \(B_n(t) = \binom{n}{t}\) to a smooth height-shift comparison requires handling three obstacles: the finite support endpoints \(t \in \{0, \dots, n\}\), integrality of the height field, and the random set of excluded (non-shiftable) edges.

\paragraph{Gaussian decomposition and polymer repair.}
Fix a small \(\epsilon > 0\), a width \(h\), \(m = 10^6 h\), and a margin \(R\) with \(2 m^2 \le \epsilon R\). Declare a center \(c\) \emph{admissible} if \(R + m \le c \le n - R - m\), and for each admissible center define the linear slope \(s_c = \log(n - c) - \log(c + 1)\) and the truncated Gaussian kernel
\begin{equation}\label{eq:gauss-kernel}
  W(c, u) = B_n(c) \frac{\ee^{s_c u - 2\epsilon - \delta u^2}}{\sum_{\abs{j} \le h} \ee^{-\delta j^2}},
  \qquad
  \delta = \frac{2^{-520}}{10^6}.
\end{equation}
The exact binomial remainder is defined using only admissible shifted centers:
\begin{equation}\label{eq:gauss-rem}
  D_n(t) = B_n(t) - \sum_{\abs{u} \le h} \mathbf{1}_{\{R + m \le t - u \le n - R - m\}} W(t - u, u).
\end{equation}
While the lower bound \((1 - \ee^{-\epsilon}) B_n(t) \le D_n(t)\) holds on the broad support, the upper bound \(D_n(t) \le 3\epsilon B_n(t)\) holds on the \emph{narrower interior region} \(R + m + h \le t \le n - R - m - h\), where all \(2 h + 1\) shifts \(t - u\) remain admissible. To extend the free coordinates \(u\) to all integers without losing positivity, we group oversized fluctuations into connected components on the dual lattice and subtract a supported integer height curl returning each component's currents to \([-m, m]\) around their centers. Solving the finite inversion problem \(P f = 1\) for the compatible polymer operator \((P f)(T) = \sum_{J\text{ compat},\,S_i \subset T} (\prod_{i \in J} a_i) f(T \setminus \bigcup_{i \in J} A_i)\) in the weighted supremum norm \(2^{\abs{T}}\) shows that all residual coefficients remain strictly positive once \(h\) is chosen large enough that the Gaussian tail \(\exp(-\Omega(h^2 \ell))\) beats the \(1{,}296^\ell\) combinatorial factor and linear \(m \ell\) cost.

\paragraph{Periodized integer translations and dyadic multiscale release.}
Conditioning on the revealed edges and centers, we expand the revealed set along connected defect clusters until every remaining integer-difference cycle is consistent, ensuring that unrevealed currents admit a representative bounded by \(2 h\). On the enlarged sum over integer shifts and rotated integer heights, each edge weight \(w(x) = \exp(\sum_e p_e(x_e))\) has \(p_e(u) + \delta u^2\) convex. Therefore any unit insertion \(v\) of Dirichlet energy \(\sum_e v_e^2 \le 2 B + 8\) obeys the chord inequality
\begin{equation}\label{eq:chord}
  w(x + v) + w(x - v) \ge q(B) w(x),
  \qquad
  q(B) = 2\exp\bigl(-\delta(2 B + 8)\bigr).
\end{equation}
To replace integer steps by a spread-out low-energy insertion \(v\) while preserving a nonnegative periodic constraint density \(a(x)\) of period \(1\) along direction \(t\) for which \(w(x) a(x)\) is summable (with the sector observable invariant along \(t\)), we average \(c\,a(x - u t)\) over a fine rational grid \(u_j = j / d_0 \in [0, 1)\) and assign the nonnegative complementary density
\begin{equation}\label{eq:split-phase}
  a(x) \cdot \frac{1}{d_0} \sum_{j = 0}^{d_0 - 1} \frac{(1 - u_j) w(x) + u_j w(x + t) - c\,w(x + u_j t)}{w(x)}
\end{equation}
to a residual component. Under the smoothness comparison for \(w\), tuning \(c\) via the central-sector mass ensures that the residual component carries exactly \(2^{-520}\) of the central sector, while the translation-averaged component is invariant under the rational-grid shifts \(t / d_0\) (together with all inherited periods).

Starting from a continuum divergence flow of energy at most \(B / 8\) (taking \(B = 192(1 + \log(1 + R_{\mathrm{cell}}))\) for a pair opening at coarse distance \(R_{\mathrm{cell}}\), and \(B = 8\) for a unit winding around the torus), we release constrained clusters across dyadic scales by subtracting rotated local primitives so that the flow vanishes on every excluded edge. Rounding the resulting height field down to the grid \(L_{\mathrm{cell}}^{-1} \Z\) preserves every required zero (since the base flow is integral) while at most doubling the energy plus \(8\). Under the dyadic witness bounds (propagated across connected defect enlargements), the resulting multiplier \(g \in [0, 1]\) multiplying~\eqref{eq:chord} has mean at least \(1/2\), yielding both fundamental planar comparison inequalities simultaneously:
\begin{equation}\label{eq:planar-supply}
  O_1 + O_0 \ge \frac{1}{4} q(192) (1 + R_{\mathrm{cell}})^{-384\delta} Z_c,
  \qquad
  \E_c\!\bigl[(a_j + \mathrm{crossings}_i(t))^2\bigr] \ge \frac{q(8)}{32},
\end{equation}
where \(a_j \in \R\) is an arbitrary shift allowed to depend on the exterior data and label list \(j\), and the second inequality averages over \(j\) without requiring simultaneous success on every realization.

Translating both endpoints to avoid the designated first-gate site (Section~\ref{subsec:det-ensemble}) and centering the coarse grid at the translated first site ensures \(R_{\mathrm{cell}} \le R(y - x)\) even with the enlarged remainder cell. Passing through~\eqref{eq:retained-mass}, the pin-entrance factor \(2\), the rescaling \(\sigma^{-2}\), and transpose symmetry as \(n \to \infty\) gives \(G(x, y) \ge [q(192)/(32 \sigma^2)](1 + R(y - x))^{-384\delta}\) at nonadjacent sites; combining with~\eqref{eq:short-coherence} and \(\sigma \le A / \sqrt{\nu}\) yields the algebraic lower bound in~\eqref{eq:bkt-2d} with \(\alpha = 384\delta \in (0, 1)\). Since \(1 + R(y - x) \le L\) for all \(x, y \in \Lambda_L^{(2)}\) and \(\alpha < 1\),
\begin{equation}\label{eq:occ-linear}
  N_{0, L} = \frac{1}{L^2} \sum_{x, y \in \Lambda_L^{(2)}} G(x, y)
  \ge L^2 \cdot c_2 \nu L^{-\alpha}
  \ge c_2 \nu L \to +\infty
  \qquad (L \to \infty),
\end{equation}
while \(\lim_{L \to \infty} m_L = 0\) holds unconditionally by Proposition~\ref{prop:upper-2d}(1).

\begin{proposition}[Two-dimensional algebraic lower bound and uniform-mode limits]\label{prop:bkt-2d}
For every \(K \ge 10^{25}\), \(c_2 = \min\{1/12{,}800{,}000,\; q(192)/(32 A^2)\}\), and \(\alpha = 384\delta \in (0, 1)\), there exist \(\nu_0 > 0\) and, for each \(\nu \in (0, \nu_0]\), constants \(\varepsilon > 0\) and \(L_0 \ge 4\) such that for all \(t, U > 0\) with \(t/U < \varepsilon\), all \(L \ge L_0\), and all \(\beta\) satisfying \(\nu(\beta J) \ge D_K\), the two-dimensional ensemble at \(\mu = \mu_2\) obeys
\begin{equation}\label{eq:prop-2d}
  c_2 \nu\,(1 + R(y - x))^{-\alpha} \le G(x, y) \le 1{,}200{,}000\,\rho_2\,(1 + R(y - x))^{-\gamma}
\end{equation}
for all \(x, y \in \Lambda_L^{(2)}\), and for every fixed allowed \(\beta\) one has \(N_{0, L} \ge c_2 \nu L \to +\infty\) and \(m_L \to 0\) as \(L \to \infty\).
\end{proposition}

\section{Superfluid Stiffness and Parameter Assembly}\label{sec:stiffness}

To establish the strictly positive pair stiffness lower bounds~\eqref{eq:flux-bounds}--\eqref{eq:stiff-positive} along every coordinate axis in both dimensions, we connect the real logarithmic derivative \(W(T) = \beta s(T) / L\) in the determinant ensemble to the planar winding variance in~\eqref{eq:planar-supply}, stack parallel planes to recover the three-dimensional volume scaling, and assemble the common parameter hierarchy across both dimensions and all axes.

\subsection{Gauge-seam control of the logarithmic derivative}\label{subsec:stiff-score}

For each nonsingular closed record \(T\), multiplying the derivative matrix \(\dot M_T\) of Section~\ref{subsec:det-ensemble} by \(\beta\) yields entries \(\alpha_i(x, y) (M_T)_{uv}\), where \(\alpha_i(x, y) = +1\) for \(x = y + e_i\), \(-1\) for \(x = y - e_i\), and \(0\) otherwise, so \(\beta s(T) = \beta \tr(M_T^{-1} \dot M_T)\). Comparing \(W(T) = \beta s(T) / L\) to the total lifted signed displacement \(D_i(T)\) of the mobile paths along axis \(i\) requires controlling both the interior principal blocks and the derivative of the exterior Schur correction in~\eqref{eq:schur-ratio}.

For any matrix correction \(I + X\) with \(I + u X\) invertible on \([0, 1]\) and tangent \(D\), applying the mean value theorem to \(u \mapsto u \tr((I + u X)^{-1} D)\) yields an intermediate \(u \in (0, 1)\) with \(Z = (I + u X)^{-1}\) such that
\begin{equation}\label{eq:mvt-trace}
  \tr\bigl((I + X)^{-1} D\bigr) = \tr(Z D Z).
\end{equation}
Because \(u Z [Q, X] Z = Z Q - Q Z\) has vanishing diagonal entries for every diagonal matrix \(Q\), we may translate the coordinate gauge seam separately for \emph{each} diagonal entry of~\eqref{eq:mvt-trace} to the antipodal coordinate at distance \(\lfloor L/2 \rfloor\) from the observed site; after accounting for neighboring-site offsets, every uncanceled local contribution lies at distance at least \(\lfloor L/2 \rfloor - 2\). On a quiet block, a local coordinate ramp cancels all nearby derivatives; on a moving block, assigning the reference coordinate to one side and the signed unit offset to the other cancels the tangent of the principal block and extracts exactly one signed step per move by the row imbalance of Section~\ref{subsec:det-schur}. Every uncanceled derivative lies across the distant seam and carries the exponential inverse factor \(2^{-\lfloor L/2 \rfloor + 2}\).

Differentiating the Schur factor in~\eqref{eq:schur-ratio} produces \(\dot K G_e + K \dot G_e\) for \(K = L_A - L_{A'}\). The second term integrates a product of two inverse entries meeting at a \emph{shared} gate. To avoid a singular coincidence on that gate, in each coarse band \(z\) of \(k\) steps at distance \(\rad(z - y)\) from a reference band \(y\), define the spacing scale
\begin{equation}\label{eq:spacing-scale}
  r = \left\lfloor \frac{k}{4 L^9 2^{\rad(z - y)}} \right\rfloor
\end{equation}
and exclude pins within \(2 r\) steps of band boundaries or of one another. Every remaining free step belongs to an uninterrupted free run of length at least \(r + 1\), along which the identity \(M_T^{-1} M_T = I\) controls the oscillation of the one-sided integrated inverse. Averaging over the run bounds the shared-gate inverse by a polynomial in \(L\) times \(2^{\rad(z - y)}\), which is absorbed by the band decay of the second propagation leg. Letting \(\lambda_{\mathrm{clk}} = 2 \beta U V / M_* = O_{t, U}(L^3)\) (with \(M_* = \lfloor \beta J \rfloor\) coarse bands), the excluded-pin mass per reference band is at most \(2 Z (4 \lambda_{\mathrm{clk}} + 2 \lambda_{\mathrm{clk}}^2) / L^9\). Crucially, the union bound is taken only over a selected set \(B\) of reference bands covering the scan window, whose cardinality \(\abs{B}\) is bounded by the window length plus \(1\) \emph{independently of \(\beta\)} (rather than summing over all \(\lfloor \beta J \rfloor\) coarse bands), keeping the total clock-exclusion cost below \(1/4\) uniformly in \(\beta\) for large \(L\). Background steps cancel when comparing two records in the same class, yielding the score-control estimate.

\begin{proposition}[Temperature-uniform score comparison]\label{prop:score}
Fix \(\theta = 1/32\) and \(B_L = 2\theta / L = 1 / (16 L)\). For any fixed allowed couplings \(t, U > 0\), there exists a side-length threshold \(L_{\mathrm{sc}}(K, \nu, t, U)\) (independent of \(\beta\)) such that for all \(L \ge L_{\mathrm{sc}}\), all allowed \(\beta\), and any two nonsingular, admissible closed records \(T, T'\) belonging to the same gauged exterior class on a certified mesh,
\begin{equation}\label{eq:score-control}
  \left\lvert W(T') - W(T) - \frac{D_i(T') - D_i(T)}{L} \right\rvert \le B_L = \frac{1}{16 L}.
\end{equation}
\end{proposition}

\subsection{Conditional variance stacking across planes}\label{subsec:stiff-stack}

In two dimensions, the single-plane winding variance in~\eqref{eq:planar-supply} already scales correctly with \(L^2 / V = 1\). In three dimensions, by contrast, the physical prefactor is \(L^2 / V = 1 / L\), so a single winding plane would leave a bound decaying like \(1/L\). We recover a strictly positive volume-independent bound in three dimensions by choosing one of the two remaining coordinate axes to index
\begin{equation}\label{eq:plane-count}
  M = \begin{cases}
    1 & (d = 2),\\
    \lfloor L / (4 w) \rfloor & (d = 3)
  \end{cases}
\end{equation}
parallel two-dimensional planes of coarse cells of width \(4 w\), while the tested axis \(i\) and the remaining orthogonal axis span each plane (Figure~\ref{fig:mechanism}(b)).

We restrict the coarse edge labels of~\eqref{eq:binomial-currents} to stay within individual planes, while private and cell matchings may still connect different planes subject to the underlying geometric eligibility and path-support constraints. Once the exterior conditioning data and complete label list \(j\) are fixed, the demands and capacities on each plane \(\ell \in \{1, \dots, M\}\) are determined, so the closed binomial sum~\eqref{eq:binomial-currents} factorizes exactly across planes \(\ell = 1, \dots, M\) (without asserting any independence of the underlying electronic states). Writing each mobile path's lifted displacement as its coarse-cell corner change plus intra-cell offsets, the bijection fixes the sum of endpoint coordinates, while the short-lift bounds restrict any period discrepancy to a single period; consequently, for fixed \(j\), differences of \(D_i(T) / L\) coincide identically with differences of \(\sum_{\ell = 1}^M C_\ell\), where \(C_\ell\) counts the edge-label crossings across the seam of plane \(\ell\) along axis \(i\).

Let \(\bar C_\ell(j)\) denote the conditional mean of \(C_\ell\) given the exterior data and label list \(j\). Because the planar current sums factorize at fixed \(j\), the centered variables \(C_\ell - \bar C_\ell(j)\) are conditionally orthogonal across distinct planes \(\ell \ne \ell'\), and orthogonal to every function of \(j\). Hence, for any list-dependent real offset \(a_j\),
\begin{equation}\label{eq:variance-stack}
  \E_c\!\left[\Bigl(a_j + \sum_{\ell = 1}^M C_\ell\Bigr)^2\right]
  \ge \sum_{\ell = 1}^M \E_c\!\bigl[(C_\ell - \bar C_\ell(j))^2\bigr]
  \ge M\,\frac{q(8)}{32},
\end{equation}
where each term in the sum invokes the second inequality of~\eqref{eq:planar-supply} on plane \(\ell\) with shift \(-\bar C_\ell(j)\) while absorbing the other \(M - 1\) planes' closed sums into the nonnegative exterior weight. Notice that~\eqref{eq:variance-stack} averages over each plane separately and never requires simultaneous good events across all \(M\) planes.

Choosing one reference record \(T_j\) in each positive-mass class and combining~\eqref{eq:score-control} with~\eqref{eq:variance-stack} via \((u + v)^2 \ge u^2 / 2 - v^2\) yields
\begin{equation}\label{eq:W2-lower}
  \E_c[W^2] \ge M \left(\frac{q(8)}{64} - 2 B_L^2\right) \ge \frac{M}{128},
\end{equation}
where we used \(q(8) = 2\exp(-24\delta) \ge 2(1 - 24\delta) \ge 1\) and \(2 B_L^2 = 2/(16 L)^2 \le 1/128\) for all \(L \ge 4\) (in fact \(2(1/16)^2 = 1/128\)). Since \(V = L^2 = 1 \cdot b_2 L^2\) in \(d = 2\) and \(V = L^3 \le M (8 w) L^2 = M (128 s) L^2 = M b_3 L^2\) in \(d = 3\) (accounting for the enlarged remainder cell of width at most \(8 w\)), restricting the full electronic sum to the retained closed ensemble (which has mass \(Z_c \ge Z_n / 2\) by~\eqref{eq:retained-mass}) and recalling \(W = \beta s / L\) yields, along arbitrarily fine certified meshes \(n\),
\begin{equation}\label{eq:mesh-stiff}
  \frac{\beta}{V Z_n} \sum_T p(T) T_0^2 s(T)^2
  \ge \frac{L^2}{\beta V} \frac{Z_c}{Z_n} \E_c[W^2]
  \ge \frac{L^2}{\beta V} \frac{M}{256}
  \ge \frac{1}{256 b_d \beta}.
\end{equation}
By~\eqref{eq:singular-drop} and Proposition~\ref{prop:det-limit}, passing along the cofinal sequence of certified meshes gives \(\Upsilon_{+, i} - \Upsilon_{-, i} \ge (256 b_d \beta)^{-1}\). Subtracting the opposite-spin bound~\eqref{eq:spin-decay} from Proposition~\ref{prop:spin-decay} yields the finite-volume stiffness lower bound.

\begin{proposition}[Finite-volume pair stiffness lower bound]\label{prop:stiff-lower}
For every \(K \ge 10^{25}\) and every dimension \(d \in \{2, 3\}\) and axis \(i \in \{1, \dots, d\}\), there exist \(\nu_0 > 0\) and, for each \(\nu \in (0, \nu_0]\), a positive hopping threshold \(\varepsilon > 0\) and a temperature-independent side threshold \(L_0(K, \nu, t, U)\) (for each \(0 < t/U < \varepsilon\)) such that for all \(L \ge L_0\) and all \(\beta\) with \(\nu(\beta J) \ge D_K\),
\begin{equation}\label{eq:prop-stiff-lower}
  \Upsilon_{d, L, i} \ge \frac{1}{256 b_d \beta} - 65{,}536\,J L^d 2^{-L},
  \qquad
  b_3 = 128 s,\quad b_2 = 1.
\end{equation}
\end{proposition}

\subsection{Parameter hierarchy and proof of Theorem~\ref{thm:main}}\label{subsec:stiff-assembly}

Checking that no circularity occurs among the thresholds \(K, \nu, t/U, L, \beta\), and the time mesh \(n\) completes the proof of Theorem~\ref{thm:main}:

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(K \ge 10^{25}\), and define the explicit witnesses \(c_3, c_2 > 0\) and \(\alpha = 384\delta \in (0, 1)\) by~\eqref{eq:explicit-witnesses}.
\begin{enumerate}
  \item \emph{Geometry and integer-current parameters (depending only on \(K, d\)).} Choose the relative bridge width \(v \in (0, 1/8]\), displacement cutoffs, and geometric margins. Because the common factor \(\ee^{\nu\Theta}\) cancels in the allocation ratio, \(\eta_* > 0\) and the coarse-edge degree bound are fixed before choosing \(H\). Fix the current-comparison parameters and small loss tolerances of Section~\ref{sec:currents}.
  \item \emph{Dilution threshold \(\nu_0(K) > 0\).} Choose \(H\) sufficiently large to meet the label-count exponential bounds. Shrink \(\nu_0 > 0\) so that for every \(\nu \in (0, \nu_0]\), one has \(\nu \le 10^{-11}\), \((K + 1)^2 \nu \le 1\) (whence \(s = \lceil K / \sqrt{\nu} \rceil \ge 4\), \(\log s \ge 1\), and \(\rho_2 = \nu\log s > 0\)), both population scales \(\nu w^3\) and \(\rho_2 w^2\) are large enough for thinning with cap \(\lceil (8\kappa + 2) H \rceil\), and the repeated-return scale \(m\) in \(d = 2\) satisfies the dyadic witness bounds (using a compressed subadditive metric for probability decay while retaining ordinary lattice distances for collisions and openings).
  \item \emph{Common hopping threshold \(\varepsilon(K, \nu) > 0\) (independent of \(L, \beta\)).} With \(\nu \in (0, \nu_0]\) fixed, partition the bounded scan window of exchange duration at most \(8 w^2\) into stationary endpoint bins and central bins with prescribed precision tolerances. Then choose \(Y = (U/t)^{1/100}\) large enough to satisfy all local log-determinant, exterior-buffer, pin-window, box-occupation-moment, and pin-reading comparison estimates of Sections~\ref{sec:determinant}--\ref{sec:currents}, and intersect the resulting \(t/U\) bound with \(\nu^2 / 10^{15}\) (ensuring Propositions~\ref{prop:density-coherence}, \ref{prop:upper-2d}, and~\ref{prop:spin-decay}) across both \(d = 2, 3\) and all \(2 + 3 = 5\) coordinate axes.
  \item \emph{Temperature-independent side threshold \(L_0(K, \nu, t, U)\).} Fix \(t, U > 0\) with \(t/U < \varepsilon\). Intersect the finite family of side-length thresholds from Propositions~\ref{prop:density-coherence}, \ref{prop:odlro-3d}, \ref{prop:bkt-2d}, \ref{prop:score}, and~\ref{prop:stiff-lower} (including \(L \ge \sqrt{1/\nu}\) and the polynomial-versus-exponential cutoff for~\eqref{eq:score-control}) across both dimensions and all axes. Notice that none of these cutoffs depends on \(\beta\).
  \item \emph{Coarse time bands and fine-mesh limits at fixed \((L, \beta)\).} For any \(L \ge L_0\) and any \(\beta\) satisfying \(\nu(\beta J) \ge D_K = 10^{24} + 128 \cdot 256 (K + 1)^2\), notice \(\beta > 0\) automatically and the temperature condition supplies enough exchange time \(\beta J \ge 128 w^2\) to accommodate the scan window and smoothing buffers using \(M_* = \lfloor \beta J \rfloor\) coarse bands of exchange width in \([1, 4/3]\). At this fixed finite system, each observable (three-dimensional pair correlation, two-dimensional pair correlation, and pair stiffness along each axis) selects its own finite threshold grids, additive trace tolerances, and cofinal sequence of arbitrarily fine certified meshes \(n \to \infty\); passing to the limit for each observable via Proposition~\ref{prop:det-limit} and combining the resulting electronic inequalities yields~\eqref{eq:density-bounds}--\eqref{eq:flux-bounds} simultaneously, without requiring a single shared mesh subsequence.
  \item \emph{Volume-uniform positive stiffness and 2D limits.} Finally, fix any allowed finite \(\beta\) obeying~\eqref{eq:temp-window}. Since \((512 b_d \beta)^{-1} > 0\) is fixed and \(65{,}536\,J L^d 2^{-L} \to 0\) as \(L \to \infty\), choosing \(L_1 \ge L_0\) large enough that \(\mathcal{R}_{d, L} \le (512 b_d \beta)^{-1}\) for all \(L \ge L_1\) yields~\eqref{eq:stiff-positive} from~\eqref{eq:flux-bounds}, while Proposition~\ref{prop:bkt-2d} supplies~\eqref{eq:occ-limits}.
\end{enumerate}
This completes the proof.
\end{proof}

\section{Discussion and Open Problems}\label{sec:discussion}

\subsection{Experimental relevance and strong-coupling interpretation}\label{subsec:disc-exp}

From a condensed-matter perspective, Theorem~\ref{thm:main} provides a microscopic, nonperturbative foundation for the low-temperature paired superfluid phase of the doped attractive Fermi--Hubbard model~\eqref{eq:intro-H} in both two and three dimensions. In ultracold fermionic gases loaded into optical lattices (such as \({}^6\mathrm{Li}\) or \({}^{40}\mathrm{K}\) mixtures tuned to an attractive \(s\)-wave Feshbach resonance), quantum gas microscopy has resolved doublon densities and charge-density-wave correlations~\cite{mitra2018}, as well as nonlocal fermion pairing through spin- and density-resolved measurements~\cite{hartke2023}, while a recent three-dimensional optical-lattice study~\cite{zhu2026} reports evidence for lattice superfluidity across interaction strengths and dopings inferred from the temperature-dependent doublon fraction and corroborated by DQMC. Whereas those experiments primarily probe local doublon populations and short-range pair structure, Theorem~\ref{thm:main} directly controls macroscopic center-of-mass phase coherence: in \(G(x, y) = \langle b_x^\dagger b_y \rangle\), both electrons in each pair operator occupy the same site and the separation between \(x\) and \(y\) measures how far the pair remains coherent, while the helicity modulus \(\Upsilon_{d, L, i}\) measures the free-energy curvature against twisting that phase around the torus.

In the strong-attraction dilute regime \(U \gg t\), \(\nel < 1/2\), the second-order description of~\eqref{eq:intro-H} models tightly bound on-site doublons as hard-core bosons with effective hopping amplitude \(J = 2 t^2 / U\) and nearest-neighbor repulsion \(2 J = 4 t^2 / U\) per undirected bond~\cite{robaszkiewicz1981,nsr1985,micnas1990}, motivating the energy scale in~\eqref{eq:temp-window}. Our proof clarifies two subtle features that are easily obscured in heuristic bosonic mappings. First, keeping \(t/U > 0\) fixed before taking the thermodynamic limit means that virtual broken-pair excitations cannot simply be truncated away across the bulk; controlling them without accumulating an extensive error requires keeping the exact electronic determinant square~\eqref{eq:det-identity} and exact weight factorization~\eqref{eq:exact-factor} rather than projecting onto doubly occupied states (compare~\cite{grover2026}, which uses strong-coupling pair-breaking bounds to control ground-state gap and \(\pi\)-flux sensitivity, whereas here Proposition~\ref{prop:spin-decay} exponentially suppresses the opposite-spin twist curvature at finite temperature and Theorem~\ref{thm:main} establishes positive physical pair stiffness). Second, on bipartite lattices doping away from half filling (\(\nel < 1/2\)) explicitly breaks the half-filled \(SO(4)\) pseudospin symmetry relating \(s\)-wave pairing and checkerboard CDW order~\cite{yangZhang1990}. While our proof invokes spin-space reflection positivity~\cite{lieb1989} to establish \(G(x, y) \ge 0\), its long-range correlation and stiffness architecture avoids the spatial reflection-positivity assumptions of conventional infrared-bound proofs~\cite{dls1978,fils1978} and applies identically on tori of both odd and even side length.

\subsection{Staggered versus uniform momentum in three dimensions}\label{subsec:disc-staggered}

Theorem~\ref{thm:main} establishes strict positivity of the uniform-momentum pair correlation \(\inf_{x, y} G(x, y) \ge c_3 \nu^{3/2}\) and macroscopic uniform pair mode density \(m_L \ge c_3 \nu^{3/2}\) in three dimensions away from half filling. It is instructive to clarify why this result does not conflict with an earlier paper of Su and Zhao~\cite{suZhao1995}, which claimed (specifically in the passage from equations~(9) to~(10) of~\cite{suZhao1995}) that finite-temperature pairing ODLRO cannot occur away from half filling in the three-dimensional Hubbard model.

On an even torus \(\Lambda_L^{(3)}\) (\(L\) even), let \(\varepsilon_x = (-1)^{x_1 + x_2 + x_3}\) be the checkerboard sign, \(\eta^- = \sum_x \varepsilon_x b_x\), \(\eta^+ = (\eta^-)^\dagger\), and \(h = U + 2\mu\). Because the staggered phase cancels the hopping commutator on every nearest-neighbor bond while \([d_x, b_x] = -b_x\) and \([n_{x\uparrow} + n_{x\downarrow}, b_x] = -2 b_x\), one has the exact algebraic identities~\cite{yang1989}
\begin{equation}\label{eq:eta-comm}
  [H, \eta^-] = h \eta^-,
  \qquad
  [\eta^+, \eta^-] = N - V.
\end{equation}
Cyclicity of the Gibbs trace gives \(\langle \eta^- \eta^+ \rangle = \ee^{-\beta h} \langle \eta^+ \eta^- \rangle\), and translation invariance yields, for every \(h \ne 0\), the exact staggered sum rule
\begin{equation}\label{eq:staggered-sum}
  \sum_{x \in \Lambda_L^{(3)}} \varepsilon_x G(x, 0)
  = \frac{1}{V} \langle \eta^+ \eta^- \rangle
  = \frac{\nel - 1}{1 - \ee^{-\beta h}}.
\end{equation}
In our dilute regime, \(\nel < 1/2 < 1\) and \(h = (\nu - 12) J < 0\), so both numerator and denominator in~\eqref{eq:staggered-sum} are negative and the staggered sum is finite and positive. Crucially, however,~\eqref{eq:staggered-sum} constrains only the \emph{staggered} Fourier mode \(k = (\pi, \pi, \pi)\), not the uniform mode \(k = (0, 0, 0)\).

The argument of~\cite{suZhao1995} infers from the uniform boundedness of the finite-volume staggered sum~\eqref{eq:staggered-sum} that the infinite-volume alternating series converges and hence that its individual shell sums must tend to zero. A direct counterexample shows why that inference fails even for a positive-definite translation-invariant kernel: fix \(a, b > 0\) and set
\begin{equation}\label{eq:counter-kernel}
  C_L(x, y) = a + b\,\mathbf{1}_{x = y}
  \qquad (x, y \in \Lambda_L^{(3)},\; L \text{ even}).
\end{equation}
Its quadratic form is \(a \abs{\sum_x f(x)}^2 + b \sum_x \abs{f(x)}^2 \ge 0\). On every even torus, the staggered column sum is \(\sum_x \varepsilon_x C_L(x, 0) = b\) (bounded uniformly in \(L\)), whereas the uniform column sum is \(a V + b\) and the pointwise limit \(C_\infty(x, 0) = a + b\,\mathbf{1}_{x = 0}\) exhibits uniform ODLRO of strength \(a > 0\). On cubes \([-k, k]^3 \subset \Z^3\), the staggered partial sum is \(b + (-1)^k a\) (since \(\sum_{j=-k}^k (-1)^j = (-1)^k\)), so the shell contribution at \(k > 0\) oscillates as \(2(-1)^k a \not\to 0\). Thus a uniformly bounded finite-volume staggered sum is completely compatible with uniform-momentum pair ODLRO~\eqref{eq:odlro-3d}. (This kernel is an analytical remark illustrating the summation fallacy and is not asserted to be an electronic Gibbs correlation.)

\subsection{Open problems}\label{subsec:disc-open}

Several fundamental mathematical-physics problems remain open beyond Theorem~\ref{thm:main}:
\begin{enumerate}
  \item \emph{Temperature-uniform and ground-state stiffness.} In~\eqref{eq:stiff-positive}, our lower bound on \(\Upsilon_{d, L, i}\) scales as \((512 b_d \beta)^{-1}\) and vanishes as \(\beta \to \infty\), matching a thermal winding-variance floor rather than the quantum scale \(c J \rho_d\). Notice that because~\eqref{eq:odlro-3d} holds uniformly for all \(\beta \ge D_K / (\nu J)\) at every fixed \(L \ge L_0\), taking \(\beta \to \infty\) in the finite-dimensional Gibbs trace immediately yields the same ODLRO lower bound \(c_3 \nu^{3/2}\) for the normalized finite-volume ground-space projector in three dimensions (an elementary corollary not exported separately in Lean, which leaves open pure-state structure and two-dimensional ground-state ODLRO). By contrast, proving a temperature-uniform stiffness lower bound \(\Upsilon_{d, L, i} \ge c J \rho_d\) down to \(\beta \to \infty\), or positive stiffness and two-dimensional ODLRO directly in the doped ground state (compare~\cite{kls1988} for the XY model and~\cite{swz1993} for the superfluid criterion), remains open.
  \item \emph{Optimal density prefactors.} Our proof yields lower prefactors \(c_3 \nu^{3/2}\) in \(d = 3\) and \(c_2 \nu\) in \(d = 2\) because the bridge rescaling \(\sigma^{-d}\) enters with \(\sigma \sim K / \sqrt{\nu}\). Improving these lower prefactors to match the physical pair density \(\nu\) in \(d = 3\) and \(\rho_2 = \nu\log s\) in \(d = 2\) would sharpen the dilute scaling.
  \item \emph{Coupling strength and the approach to half filling.} Extending rigorous pairing and stiffness bounds beyond the dilute strong-attraction regime \(t/U < \varepsilon(K, \nu)\) to intermediate coupling or the weak-coupling BCS regime~\cite{nsr1985} (where extensive DQMC maps \(T_c\) across filling and interaction strength~\cite{fontenele2022}) remains a major open challenge. Even at strong attraction, Theorem~\ref{thm:main} covers only dilute densities \(\nel < 1/2\), well below the half-filled point \(\nel = 1\) where bipartite pseudospin symmetry links pairing and checkerboard charge correlations~\cite{yangZhang1990}; resolving how pair order and superfluid stiffness behave as \(\mu \to -U/2\) after the thermodynamic limit remains open.
  \item \emph{The BKT transition and critical behavior.} While rigorous high-temperature analyticity and exponential clustering for Hubbard models are established at sufficiently small \(\beta t\)~\cite{ueltschi1999}, Theorem~\ref{thm:main} certifies only the low-temperature paired superfluid phase, without proving a matching high-temperature exponential-decay phase on the pair-hopping scale \(J\), uniqueness of the transition temperature \(T_c\), or the renormalization-group predicted critical exponent \(\eta = 1/4\)~\cite{kosterlitz1974} and dimensionless universal Nelson--Kosterlitz stiffness jump \(2/\pi\)~\cite{nk1977}. In comparing the Nelson--Kosterlitz prediction with the equilibrium twist curvature \(\Upsilon_{2, L, i}\) on a periodic two-dimensional torus, one must also account for the contribution of global winding sectors~\cite{ps2000} (for a rigorous proof of the classical planar BKT transition, see~\cite{fs1981}; for recent large-scale AFQMC finite-size scaling of the two-dimensional attractive Hubbard condensate fraction across \(T_{\mathrm{BKT}}\), which is distinct from our on-site uniform pair-mode density \(m_L\), see~\cite{he2026}).
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All three main results underlying Proposition~\ref{prop:micro} and Theorem~\ref{thm:main} have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 Lake package \code{attractive_hubbard_pairing} (revision \code{8342b6e}, publicly available at \url{https://github.com/takkyu2/attractive-hubbard-pairing-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25771615}). No theorem from the mathematical-physics literature is assumed as an axiom, and no numerical computation, random sampling, or external solver enters any proof. All three comparison targets depend exclusively on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Specification isolation and target concordance}\label{subsec:app-concordance}

The standalone repository contains 2,657 tracked files totaling 9,825,626 bytes (9.37~MiB), including 2,631 Lean \code{module} files totaling 228,668 physical lines: \code{Challenge.lean}, \code{Solution.lean}, 2,567 modules in \code{Pairing/}, and 62 modules in \code{QXY/}. Every Lean source file begins with \code{module}, contains zero \code{sorry} or \code{native_decide} placeholders, and stays far below the 10,000-line per-file limit (longest file: \code{Pairing/SeasonKeyOutput.lean} at 371 lines).

The independent specification \code{Challenge.lean} (228 physical lines, 9,868 bytes) imports only 9 pinned \code{Mathlib.*} submodules, defines the finite-torus electronic model, observables, and quantifier predicates inside namespace \code{AH}, and declares three question-only \code{private axiom} slots (\texttt{problem}\textsubscript{1}, \texttt{problem}\textsubscript{2}, \texttt{problem}\textsubscript{3}) passed directly to three matching public theorem headers. The proof entry point \code{Solution.lean} (15 lines) never imports \code{Challenge.lean}, obtains an independent definition-equivalent copy of the model and statements from \code{Pairing/Model.lean}, \code{Pairing/Response.lean}, and \code{Pairing/Questions.lean}, proves all three targets with zero custom axioms, and excludes the three private question slots from its environment. Table~\ref{tab:concordance} maps all three comparison targets in \code{comparator.json} order to the numbered results of Section~\ref{sec:model}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the three comparison targets in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{AH}, in \code{comparator.json} order) and the results of this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}p{1.90cm}>{\raggedright\arraybackslash}p{4.65cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Target (\code{AH.*}) & Result & Proof entry & Statement summary \\
\midrule
1 & \code{fermions} & Prop.~\ref{prop:micro}(1) & \code{AH.canonical}\newline(\code{Pairing/ModelCheck.lean}) & Canonical anticommutators \(\{c_{xs}, c_{yr}\} = 0\) and \(\{c_{xs}, c_{yr}^{\mathsf{T}}\} = \delta_{xy}\delta_{sr} I\) on every finite type \(X\) (\code{AH.CAR}) \\
2 & \code{peierls_response} & Prop.~\ref{prop:micro}(2) & \code{AH.physical}\newline(\code{Pairing/ModelCheck.lean}) & Symmetry of \(H\), \(Z > 0\), exact single-electron Peierls phase equivalence, Hermiticity and real positive trace at all angles, \(F_i'(0) = 0\), and differentiability of \(F_i'\) at \(0\) (\code{AH.TwistLaw}) \\
3 & \code{paired_phases} & Thm.~\ref{thm:main} & \code{AH.Ordered.low_temperature}\newline(\code{Pairing/TorqueResult.lean}) & Simultaneous dilute density bounds, 3D pair ODLRO, 2D two-sided algebraic bounds and occupation limits, and volume-uniform positive pair stiffness along all axes (\code{AH.LowTemperature}) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Library architecture and module map}\label{subsec:app-modules}

Every one of the 2,631 Lean files belongs to exactly one of the nine proof layers summarized in Table~\ref{tab:layers}. Transitive imports from \code{Solution.lean} reach every proof file in the repository: 2,629 local modules (2,567 in \code{Pairing/} and 62 in \code{QXY/}), forming a 2,630-module closure including \code{Solution.lean} with zero unreachable proof modules (Lake builds only the two roots \code{Challenge} and \code{Solution}). For provenance, all 62 modules in \code{QXY/} match the companion Apache-2.0 library \code{quantum-bkt-lean} (commit \code{df28ba81}) verbatim; six utility modules in \code{Pairing/} (\code{CycleTrace.lean}, \code{Pressure.lean}, \code{ProductLimit.lean}, \code{Shell.lean}, \code{SymmetricPart.lean}, and \code{TraceBoard.lean}) adapt helpers from \code{quantum-bkt-lean} (with \code{ProductLimit.lean} descending originally from \code{square-xxz-lean}); and \code{Pairing/Flux.lean} and \code{Pairing/Thermal.lean} adapt matrix-exponential and trace-variation utilities from the companion repository \path{cubic-bose-hubbard-bec-lean}. All remaining 2,559 modules in \code{Pairing/} are original to this formalization.

\begin{table}[htbp]
\centering\footnotesize
\caption{Exact nine-layer partition of all 2,631 Lean \code{module} files (228,668 physical lines) in \code{attractive-hubbard-pairing-lean}.}
\label{tab:layers}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.6cm}rr>{\raggedright\arraybackslash}X@{}}
\toprule
Layer & Proof component & Files & Lines & Primary modules / namespaces \\
\midrule
1 & Specifications and top-level assembly & 14 & 921 & Modules \code{Challenge}, \code{Solution} (namespace \code{AH}); \code{AH.Ordered} \\
2 & Microscopic model, Peierls twists, energy, density, 2D upper bounds & 200 & 18,980 & \code{AH}, \code{AH.Flux}, \code{AH.GibbsTrace}, \code{AH.Planar}, \code{AH.Block}, \code{AH.Rotation}, \code{AH.Effective.*} \\
3 & Opposite-spin decay and gauge polarization & 50 & 4,653 & \code{AH.Wire.*}, \code{AH.Polarization}, \code{AH.Fiber}, \code{AH.TimeGauge} \\
4 & Spacetime determinant ensemble and panel/score bounds & 329 & 26,042 & \code{AH.Records}, \code{AH.Split}, \code{AH.Spread}, \code{AH.Sweep.*} \\
5 & Matched-interval tiles, needles, and local patches & 198 & 15,170 & \code{AH.Wick.*}, \code{AH.Copy.*} \\
6 & Box populations, free walks, contact nets, and bridges & 1,043 & 86,531 & \code{AH.Census.*}, \code{AH.Seed}, \code{AH.EndPoint}, \code{AH.Route}, \code{AH.Swarm}, \code{AH.Thinning} \\
7 & Exact weight factorization, fiber mixtures, and mesh limits & 148 & 8,713 & \code{AH.Fibre.*} \\
8 & Labeled assignments, 3D overlap, 2D packets, and \code{QXY} engine & 407 & 29,084 & \code{QXY.*}, \code{AH.Label.*}, \code{AH.Roll.*}, \code{AH.Cubic.*}, \code{AH.{Park,Plate,Risk,Tie,Veil}.*} \\
9 & Season schedules, atlas classification, and multi-plane stacks & 242 & 38,574 & \code{AH.Mosaic.*}, \code{AH.Stack} \\
\midrule
 & \textbf{Total} & \textbf{2,631} & \textbf{228,668} & 2,567 \code{Pairing/} + 62 \code{QXY/} + \code{Challenge} + \code{Solution} \\
\bottomrule
\end{tabularx}
\end{table}

To keep Sections~\ref{sec:intro}--\ref{sec:discussion} free of implementation identifiers, Table~\ref{tab:module-map} maps each section of the manuscript directly to the governing Lean modules and declarations.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section concordance between the mathematical results of Sections~\ref{sec:model}--\ref{sec:stiffness} and the Lean modules and declarations in \code{attractive-hubbard-pairing-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and key declarations \\
\midrule
\S\ref{sec:model} & Fock space, CAR, Peierls twists, targets, witnesses & \code{Challenge.lean}, \code{Solution.lean}, \code{Pairing/Model.lean}, \code{Pairing/CAR.lean} (\code{c_anti}, \code{c_car}, \code{pair_tensor}), \code{Pairing/Flux.lean}, \code{Pairing/Variation.lean}, \code{Pairing/Response.lean} (\code{phases}, \code{hermitian}, \code{twisted_trace}, \code{fluxFree_derivs}, \code{response_eq}, \code{diamagnetic}), \code{Pairing/Questions.lean}, \code{Pairing/ModelCheck.lean} (\code{canonical}, \code{physical}), \code{Pairing/OrderScale.lean} (\code{span}, \code{coefficient3}, \code{coefficient2}) \\
\S\ref{subsec:elec-square}--\ref{subsec:elec-pressure} & Unpaired suppression, square completion, reference pressure, energy budget & \code{Pairing/Cold.lean}, \code{Pairing/Sharp.lean} (\code{hopConst}), \code{Pairing/Square.lean} (\code{complete_square}, \code{H_decomposition}, \code{electronic_lower}), \code{Pairing/DuhamelOrder.lean} (\code{trace_comparison}), \code{Pairing/EntropyBound.lean} (\code{reference_log}), \code{Pairing/FreeEnergy.lean} (\code{free_energy}, \code{sharp_budget}) \\
\S\ref{subsec:elec-density}--\ref{subsec:elec-upper} & Density bounds, unitary dressing, short-distance coherence, 2D upper bounds & \code{Pairing/Cell.lean}, \code{Pairing/Dressing.lean} (\code{dressed_trial}), \code{Pairing/Density.lean} (\code{cubic_density}, \code{planar_density}, \code{cubic_response_upper}, \code{planar_response_upper}, \code{relative_budget}), \code{Pairing/Distance.lean} (\code{local_coherence}, \code{cubic_coherence}, \code{planar_coherence}), \code{Pairing/OrderAdjacent.lean}, \code{Pairing/Planar.lean} (\code{power_upper}, \code{no_order}), \code{Pairing/AnnularBound.lean} (\code{annular}, \code{slope}), \code{Pairing/UpperPlane.lean} (\code{power_pos}, \code{planar_upper}) \\
\S\ref{subsec:det-spin}--\ref{subsec:det-ensemble} & Opposite-spin exponential decay and determinant limits & \code{Pairing/SpinResponse.lean} (\code{seam_exp}, \code{spin_response}, \code{spin_and_pair}), \code{Pairing/DeterminantLimit.lean} (\code{partition_limit}, \code{correlation_limit}, \code{stiffness_limit}) \\
\S\ref{subsec:det-schur}--\ref{subsec:det-prob} & Matched-interval inverses, needles, Schur ratio, box moments, bridges, classification & \code{Pairing/Tile.lean} (\code{Piece.abs_det}, \code{Piece.inv_bound}), \code{Pairing/Needle.lean} (\code{needle_back}, \code{safeBack.bound}), \code{Pairing/BoundaryPort.lean}, \code{Pairing/Panel.lean}, \code{Pairing/CellMoment.lean}, \code{Pairing/SeasonKeyRows.lean}, \code{Pairing/SeasonKeyReserve.lean}, \code{Pairing/SeasonKeyOutput.lean}, \code{Pairing/SeasonSupply.lean}, \code{Pairing/SeasonClassify.lean}, \code{Pairing/SeasonAcross.lean} \\
\S\ref{sec:currents} & Weight factorization, labeled currents, 3D ODLRO, 2D algebraic bounds & \code{Pairing/SeasonCubic.lean} (\code{Supply.cubic_lower}), \code{Pairing/SeasonSquare.lean} (\code{exponent}, \code{floor2}, \code{Supply.square_lower}), \code{Pairing/OrderThree.lean} (\code{cubic_pairs}), \code{Pairing/OrderTwo.lean} (\code{square_pairs}), \code{Pairing/OrderJoint.lean} (\code{pairs}), \code{Pairing/OrderOccupation.lean} (\code{linear}, \code{occupation}), \code{QXY/Soft.lean} (\code{rare}, \code{softness}), \code{QXY/SplitPhase.lean}, \code{QXY/PhaseBalance.lean}, \code{QXY/Reserve.lean}, \code{QXY/Earned.lean}, \code{QXY/TargetShift.lean} (\code{reward}, \code{shift_cost}, \code{shifted}) \\
\S\ref{sec:stiffness} & Score control, multi-plane variance stacking, parameter assembly & \code{Pairing/ScoreControl.lean}, \code{Pairing/AxisPrice.lean} (\code{gain}, \code{lower}, \code{unit_reward}, \code{cost}, \code{small_spin}), \code{Pairing/AxisVolume.lean}, \code{Pairing/AxisResponse.lean} (\code{Supply.axis_current}, \code{Supply.response}), \code{Pairing/EditionResponse.lean} (\code{current_lower}, \code{stiffness_lower}), \code{Pairing/AxisJoint.lean}, \code{Pairing/TorqueThree.lean} (\code{turns3}), \code{Pairing/TorqueTwo.lean} (\code{turns2}), \code{Pairing/TorqueResult.lean} (\code{joined}, \code{Small.superfluid}, \code{low_temperature}) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Independent finite-system checks and verification record}\label{subsec:app-record}

Independent of the Lean proofs and lying outside \code{comparator.json}, three deterministic Python scripts in \code{scripts/} cross-check the microscopic conventions, spacetime determinant formulas, and rational matrix identities without reading any Lean output:
\begin{itemize}
  \item \emph{Finite Fock-space Peierls and Kubo check (\code{scripts/electron.py}).} Using an independent interleaved site-spin Jordan--Wigner basis on periodic systems of shapes \((4,)\) (256 states), \((5,)\) (1,024 states), and \((3, 2)\) (4,096 states) at \(\nu = 0.32\), \(t = 0.5\), \(U = 3.25\), \(\beta = 1.7\) (outside the theorem window), the script checks CAR, Hermiticity, the full grand-canonical trace across all conserved-number sectors, seam-versus-distributed twist invariance at \(\varphi = 0.73\), and agreement of the spectral Kubo formula with five-point finite differences of \(F_i(\varphi)\) within \(2 \times 10^{-8}\) (Table~\ref{tab:electron}). A separate second-order two-particle projection test at \(t = 0.07\), \(U = 6\), \(\nu = 0.19\) on \(d \in \{2, 3\}\), \(L \in \{4, 5\}\) verifies \(J = 2 t^2 / U\), pair angle \(2 a\), and the principal-branch band minimum \(J[-\nu + 2(1 - \cos(\varphi/L))]\) at \(\varphi \in \{0, 0.81\}\).
  \item \emph{Exhaustive spacetime determinant check (\code{scripts/records.py}).} Exhaustively enumerates all 2,401 records (\(V = 3\), 4 steps; 1,218 singular) and 729 records (\(V = 4\), 3 steps; 192 singular), numerically evaluating the determinant, signed cofactor, complex-step derivative (step \(10^{-12}\)), and two-spin matrix-power identities within combined absolute and relative tolerances of \(2 \times 10^{-10}\), as well as the factor-of-two pin-entrance ratio (1.12738951 and 1.02064427).
  \item \emph{Exact SymPy rational block-inverse and Schur check (\code{scripts/exact.py}).} Verifies 689 matched-interval blocks (including single links of weight \(10^{12}\) with vanishing internal reverse block), confirms the control example \(8 I_2\) outside the safe-back hypothesis (reverse entry magnitude 4), and verifies 125 exterior Schur-complement ratio identities (45 singular modified matrices with zero exterior block \(D = 0\)) under independent row and column permutations.
\end{itemize}

\begin{table}[htbp]
\centering\footnotesize
\caption{Independent finite Fock-space Peierls and Kubo cross-checks (\code{scripts/electron.py}) at \(\nu = 0.32\), \(t = 0.5\), \(U = 3.25\), \(\beta = 1.7\) (outside the asymptotic theorem window; Kubo vs.\ five-point flux derivative agreement within \(2 \times 10^{-8}\) in all three systems).}
\label{tab:electron}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Periods & States & \(\nel\) & \(G(0, 1)\) & Equal twist \(\Upsilon_{+, 1}\) & Opposite twist \(\Upsilon_{-, 1}\) \\
\midrule
\(4\) & 256 & 0.6601719153 & 0.0354490853 & \(-0.0018073024\) & \(-0.0018687308\) \\
\(5\) & 1,024 & 0.6639932877 & 0.0363227393 & \(-0.0008649203\) & \(-0.0008739459\) \\
\(3 \times 2\) & 4,096 & 0.5204319416 & 0.0818372168 & \(0.0108438824\) & \(0.0105721572\) \\
\bottomrule
\end{tabular}
\end{table}

Full mechanical verification was executed directly on this exact 2,631-file Lean tree on an x86-64 Linux host (Lean~4.36.0, Mathlib~v4.36.0, Python~3.12.3, \code{bubblewrap}~0.12.0) on December~29, 2026 (UTC):
\begin{itemize}
  \item \emph{Fresh single-pass build and axiom audit (\code{docs/verification/verify.log}).} Cold build via \code{VERIFY_JOBS=4 ./scripts/verify.sh} exited with status~\code{0} in 1h40m00s (5,999.89~s wall time, 12,263 Lake jobs; GNU \code{time -v} max RSS 5,610,436~KiB, i.e., about 5.35~GiB). All 2,630 proof modules and 72,193 local declarations depend solely on \code{[propext, Classical.choice, Quot.sound]} with zero warnings, and all three independent Python checks (\code{scripts/electron.py}, \code{scripts/records.py}, and \code{scripts/exact.py}) passed.
  \item \emph{Dual-kernel Lake Comparator replay (\code{docs/verification/compare.log}).} Exit status~\code{0} in 2m46.52s wall time (GNU \code{time -v} max RSS 1,444,408~KiB, i.e., about 1.38~GiB). Inside \code{bubblewrap}, both \code{con-ron --jobs=2 --verified} (67,913 exported declarations accepted) and Lean's default kernel accepted all three targets (\code{Your solution is okay!}).
  \item \emph{Standalone question export and static manifest (\code{docs/verification/question.log}, \code{docs/verification/sources.sha256}).} Standalone canonical-alias compilation of \code{Challenge.lean} matched the project build over all 76,259,023 export bytes. All 2,631 Lean files committed in the standalone repository are 100\% byte-for-byte identical to the Linux-verified build and pass offline static validation via \code{scripts/check.py --manifest} (\code{code-only-lean-sha256} prefix \code{9a202782e0b4}, \code{lean-sha256} prefix \code{193abd7fe846}, and \code{inputs-sha256} prefix \code{66e91c29b223} across 2,648 verified inputs).
\end{itemize}
These records constitute a local self-assessment rather than hosted registry certification or independent peer review, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.


\clearpage
\begin{thebibliography}{99}
\raggedright
\linespread{1.02}\small
\setlength{\itemsep}{0.15\baselineskip}
\interlinepenalty=10000

\bibitem{hubbard1963}
J. Hubbard,
\emph{Electron correlations in narrow energy bands}.
Proceedings of the Royal Society of London A \textbf{276}, 238--257 (1963).
\href{https://doi.org/10.1098/rspa.1963.0204}{doi:10.1098/rspa.1963.0204}.

\bibitem{micnas1990}
R. Micnas, J. Ranninger, and S. Robaszkiewicz,
\emph{Superconductivity in narrow-band systems with local nonretarded attractive interactions}.
Reviews of Modern Physics \textbf{62}, 113--171 (1990).
\href{https://doi.org/10.1103/RevModPhys.62.113}{doi:10.1103/RevModPhys.62.113}.

\bibitem{bcs1957}
J. Bardeen, L. N. Cooper, and J. R. Schrieffer,
\emph{Theory of superconductivity}.
Physical Review \textbf{108}, 1175--1204 (1957).
\href{https://doi.org/10.1103/PhysRev.108.1175}{doi:10.1103/PhysRev.108.1175}.

\bibitem{leggett1980}
A. J. Leggett,
\emph{Diatomic molecules and Cooper pairs}.
In \emph{Modern Trends in the Theory of Condensed Matter}, eds. A. P\k{e}kalski and J. A. Przystawa, Lecture Notes in Physics \textbf{115}, 13--27 (Springer, 1980).
\href{https://doi.org/10.1007/BFb0120125}{doi:10.1007/BFb0120125}.

\bibitem{nsr1985}
P. Nozi\`eres and S. Schmitt-Rink,
\emph{Bose condensation in an attractive fermion gas: From weak to strong coupling superconductivity}.
Journal of Low Temperature Physics \textbf{59}, 195--211 (1985).
\href{https://doi.org/10.1007/BF00683774}{doi:10.1007/BF00683774}.

\bibitem{robaszkiewicz1981}
S. Robaszkiewicz, R. Micnas, and K. A. Chao,
\emph{Thermodynamic properties of the extended Hubbard model with strong intra-atomic attraction and an arbitrary electron density}.
Physical Review B \textbf{23}, 1447--1458 (1981).
\href{https://doi.org/10.1103/PhysRevB.23.1447}{doi:10.1103/PhysRevB.23.1447}.

\bibitem{yang1962}
C. N. Yang,
\emph{Concept of off-diagonal long-range order and the quantum phases of liquid He and of superconductors}.
Reviews of Modern Physics \textbf{34}, 694--704 (1962).
\href{https://doi.org/10.1103/RevModPhys.34.694}{doi:10.1103/RevModPhys.34.694}.

\bibitem{fbj1973}
M. E. Fisher, M. N. Barber, and D. Jasnow,
\emph{Helicity modulus, superfluidity, and scaling in isotropic systems}.
Physical Review A \textbf{8}, 1111--1124 (1973).
\href{https://doi.org/10.1103/PhysRevA.8.1111}{doi:10.1103/PhysRevA.8.1111}.

\bibitem{mermin1966}
N. D. Mermin and H. Wagner,
\emph{Absence of ferromagnetism or antiferromagnetism in one- or two-dimensional isotropic Heisenberg models}.
Physical Review Letters \textbf{17}, 1133--1136 (1966);
erratum \textbf{17}, 1307 (1966).
\href{https://doi.org/10.1103/PhysRevLett.17.1133}{doi:10.1103/PhysRevLett.17.1133},
\href{https://doi.org/10.1103/PhysRevLett.17.1307}{doi:10.1103/PhysRevLett.17.1307}.

\bibitem{hohenberg1967}
P. C. Hohenberg,
\emph{Existence of long-range order in one and two dimensions}.
Physical Review \textbf{158}, 383--386 (1967).
\href{https://doi.org/10.1103/PhysRev.158.383}{doi:10.1103/PhysRev.158.383}.

\bibitem{komaTasaki1992}
T. Koma and H. Tasaki,
\emph{Decay of superconducting and magnetic correlations in one- and two-dimensional Hubbard models}.
Physical Review Letters \textbf{68}, 3248--3251 (1992).
\href{https://doi.org/10.1103/PhysRevLett.68.3248}{doi:10.1103/PhysRevLett.68.3248}.

\bibitem{berezinskii1972}
V. L. Berezinskii,
\emph{Destruction of long-range order in one-dimensional and two-dimensional systems possessing a continuous symmetry group II. Quantum systems}.
Soviet Physics JETP \textbf{34}, 610--616 (1972)
[Zh. Eksp. Teor. Fiz. \textbf{61}, 1144--1156 (1971)].

\bibitem{kt1973}
J. M. Kosterlitz and D. J. Thouless,
\emph{Ordering, metastability and phase transitions in two-dimensional systems}.
Journal of Physics C: Solid State Physics \textbf{6}, 1181--1203 (1973).
\href{https://doi.org/10.1088/0022-3719/6/7/010}{doi:10.1088/0022-3719/6/7/010}.

\bibitem{scalettar1989}
R. T. Scalettar, E. Y. Loh, J. E. Gubernatis, A. Moreo, S. R. White, D. J. Scalapino, R. L. Sugar, and E. Dagotto,
\emph{Phase diagram of the two-dimensional negative-\(U\) Hubbard model}.
Physical Review Letters \textbf{62}, 1407--1410 (1989);
erratum \textbf{63}, 218 (1989).
\href{https://doi.org/10.1103/PhysRevLett.62.1407}{doi:10.1103/PhysRevLett.62.1407},
\href{https://doi.org/10.1103/PhysRevLett.63.218}{doi:10.1103/PhysRevLett.63.218}.

\bibitem{moreo1991}
A. Moreo and D. J. Scalapino,
\emph{Two-dimensional negative-\(U\) Hubbard model}.
Physical Review Letters \textbf{66}, 946--948 (1991).
\href{https://doi.org/10.1103/PhysRevLett.66.946}{doi:10.1103/PhysRevLett.66.946}.

\bibitem{assaad1994}
F. F. Assaad, W. Hanke, and D. J. Scalapino,
\emph{Temperature derivative of the superfluid density in the attractive Hubbard model}.
Physical Review B \textbf{49}, 4327--4330 (1994).
\href{https://doi.org/10.1103/PhysRevB.49.4327}{doi:10.1103/PhysRevB.49.4327}.

\bibitem{paiva2004}
T. Paiva, R. R. dos Santos, R. T. Scalettar, and P. J. H. Denteneer,
\emph{Critical temperature for the two-dimensional attractive Hubbard model}.
Physical Review B \textbf{69}, 184501 (2004).
\href{https://doi.org/10.1103/PhysRevB.69.184501}{doi:10.1103/PhysRevB.69.184501}.

\bibitem{fontenele2022}
R. A. Fontenele, N. C. Costa, R. R. dos Santos, and T. Paiva,
\emph{Two-dimensional attractive Hubbard model and the BCS--BEC crossover}.
Physical Review B \textbf{105}, 184502 (2022).
\href{https://doi.org/10.1103/PhysRevB.105.184502}{doi:10.1103/PhysRevB.105.184502}.

\bibitem{he2026}
Y.-Y. He,
\emph{Condensate fraction scaling and Berezinskii--Kosterlitz--Thouless transition of superconductivity and superfluidity}.
Chinese Physics Letters \textbf{43}, 080703 (2026).
\href{https://doi.org/10.1088/0256-307X/43/8/080703}{doi:10.1088/0256-307X/43/8/080703}.

\bibitem{sewer2002}
A. Sewer, X. Zotos, and H. Beck,
\emph{Quantum Monte Carlo study of the three-dimensional attractive Hubbard model}.
Physical Review B \textbf{66}, 140504(R) (2002).
\href{https://doi.org/10.1103/PhysRevB.66.140504}{doi:10.1103/PhysRevB.66.140504}.

\bibitem{mitra2018}
D. Mitra, P. T. Brown, E. Guardado-Sanchez, S. S. Kondov, T. Devakul, D. A. Huse, P. Schau\ss{}, and W. S. Bakr,
\emph{Quantum gas microscopy of an attractive Fermi--Hubbard system}.
Nature Physics \textbf{14}, 173--177 (2018).
\href{https://doi.org/10.1038/nphys4297}{doi:10.1038/nphys4297}.

\bibitem{hartke2023}
T. Hartke, B. Oreg, C. Turnbaugh, N. Jia, and M. Zwierlein,
\emph{Direct observation of nonlocal fermion pairing in an attractive Fermi--Hubbard gas}.
Science \textbf{381}, 82--86 (2023).
\href{https://doi.org/10.1126/science.ade4245}{doi:10.1126/science.ade4245}.

\bibitem{zhu2026}
D.-Z. Zhu, Y.-S. Zhu, Y.-F. Song, Y.-X. Wang, H.-N. Sun, S.-Y. Chen, C. Zhang, D.-J. Zhang, B.-X. Wu, Z.-J. Fan, Y.-Y. He, Q. Chen, Y. Deng, X.-C. Yao, Y.-A. Chen, and J.-W. Pan,
\emph{Observation of lattice superfluidity in the 3D attractive fermionic Hubbard model}.
Preprint \href{https://arxiv.org/abs/2612.13419v1}{arXiv:2612.13419v1} (2026).

\bibitem{lieb1989}
E. H. Lieb,
\emph{Two theorems on the Hubbard model}.
Physical Review Letters \textbf{62}, 1201--1204 (1989);
erratum \textbf{62}, 1927 (1989).
\href{https://doi.org/10.1103/PhysRevLett.62.1201}{doi:10.1103/PhysRevLett.62.1201},
\href{https://doi.org/10.1103/PhysRevLett.62.1927.5}{doi:10.1103/PhysRevLett.62.1927.5}.

\bibitem{yang1989}
C. N. Yang,
\emph{\(\eta\) pairing and off-diagonal long-range order in a Hubbard model}.
Physical Review Letters \textbf{63}, 2144--2147 (1989).
\href{https://doi.org/10.1103/PhysRevLett.63.2144}{doi:10.1103/PhysRevLett.63.2144}.

\bibitem{yangZhang1990}
C. N. Yang and S. C. Zhang,
\emph{\(SO(4)\) symmetry in a Hubbard model}.
Modern Physics Letters B \textbf{4}, 759--766 (1990).
\href{https://doi.org/10.1142/S0217984990000933}{doi:10.1142/S0217984990000933}.

\bibitem{kuboKishi1990}
K. Kubo and T. Kishi,
\emph{Rigorous bounds on the susceptibilities of the Hubbard model}.
Physical Review B \textbf{41}, 4866--4868 (1990).
\href{https://doi.org/10.1103/PhysRevB.41.4866}{doi:10.1103/PhysRevB.41.4866}.

\bibitem{shenQiu1993}
S.-Q. Shen and Z.-M. Qiu,
\emph{Exact demonstration of off-diagonal long-range order in the ground state of a Hubbard model}.
Physical Review Letters \textbf{71}, 4238--4240 (1993).
\href{https://doi.org/10.1103/PhysRevLett.71.4238}{doi:10.1103/PhysRevLett.71.4238}.

\bibitem{shenQiuTian1994}
S.-Q. Shen, Z.-M. Qiu, and G.-S. Tian,
\emph{Ferrimagnetic long-range order of the Hubbard model}.
Physical Review Letters \textbf{72}, 1280--1282 (1994).
\href{https://doi.org/10.1103/PhysRevLett.72.1280}{doi:10.1103/PhysRevLett.72.1280}.

\bibitem{gky2026}
Y. Goto, T. Koma, and H. Yoshida,
\emph{Superconductivity and low energy excitations in an attractive Hubbard model}.
Physica Scripta \textbf{101}, 325218 (2026).
\href{https://doi.org/10.1088/1402-4896/ae8e4a}{doi:10.1088/1402-4896/ae8e4a}.

\bibitem{grover2026}
T. Grover,
\emph{Rigorous lower bound on the Mott gap in the Hubbard model on arbitrary graphs}.
Preprint \href{https://arxiv.org/abs/2612.19847v1}{arXiv:2612.19847v1} (2026).

\bibitem{mishra2026}
A. Mishra and A. Senthilkumar,
\emph{N\'eel order at strong coupling in the half-filled Hubbard model}.
Preprint \href{https://arxiv.org/abs/2612.23527v3}{arXiv:2612.23527v3} (2026).

\bibitem{goel2026}
D. Goel,
\emph{N\'eel and superconducting pair order survive above absolute zero in the strong-coupling Hubbard model}.
Hexagon preprint \href{https://hexagonmath.org/2612.04547v2}{hexagon:2612.04547v2} (2026).

\bibitem{mcbryan1977}
O. A. McBryan and T. Spencer,
\emph{On the decay of correlations in \(SO(n)\)-symmetric ferromagnets}.
Communications in Mathematical Physics \textbf{53}, 299--302 (1977).
\href{https://doi.org/10.1007/BF01609854}{doi:10.1007/BF01609854}.

\bibitem{dls1978}
F. J. Dyson, E. H. Lieb, and B. Simon,
\emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions}.
Journal of Statistical Physics \textbf{18}, 335--383 (1978).
\href{https://doi.org/10.1007/BF01106729}{doi:10.1007/BF01106729}.

\bibitem{fils1978}
J. Fr\"ohlich, R. Israel, E. H. Lieb, and B. Simon,
\emph{Phase transitions and reflection positivity. I. General theory and long range lattice models}.
Communications in Mathematical Physics \textbf{62}, 1--34 (1978).
\href{https://doi.org/10.1007/BF01940327}{doi:10.1007/BF01940327}.

\bibitem{suZhao1995}
G. Su and B.-H. Zhao,
\emph{Long-range correlation of electron pairs in the Hubbard model at finite temperatures in three dimensions}.
Physics Letters A \textbf{200}, 191--194 (1995).
\href{https://doi.org/10.1016/0375-9601(95)00140-X}{doi:10.1016/0375-9601(95)00140-X}.

\bibitem{kls1988}
T. Kennedy, E. H. Lieb, and B. S. Shastry,
\emph{The XY model has long-range order for all spins and all dimensions greater than one}.
Physical Review Letters \textbf{61}, 2582--2584 (1988).
\href{https://doi.org/10.1103/PhysRevLett.61.2582}{doi:10.1103/PhysRevLett.61.2582}.

\bibitem{swz1993}
D. J. Scalapino, S. R. White, and S. Zhang,
\emph{Insulator, metal, or superconductor: The criteria}.
Physical Review B \textbf{47}, 7995--8007 (1993).
\href{https://doi.org/10.1103/PhysRevB.47.7995}{doi:10.1103/PhysRevB.47.7995}.

\bibitem{ueltschi1999}
D. Ueltschi,
\emph{Analyticity in Hubbard models}.
Journal of Statistical Physics \textbf{95}, 693--717 (1999).
\href{https://doi.org/10.1023/A:1004599410952}{doi:10.1023/A:1004599410952}.

\bibitem{kosterlitz1974}
J. M. Kosterlitz,
\emph{The critical properties of the two-dimensional xy model}.
Journal of Physics C: Solid State Physics \textbf{7}, 1046--1060 (1974).
\href{https://doi.org/10.1088/0022-3719/7/6/005}{doi:10.1088/0022-3719/7/6/005}.

\bibitem{nk1977}
D. R. Nelson and J. M. Kosterlitz,
\emph{Universal jump in the superfluid density of two-dimensional superfluids}.
Physical Review Letters \textbf{39}, 1201--1205 (1977).
\href{https://doi.org/10.1103/PhysRevLett.39.1201}{doi:10.1103/PhysRevLett.39.1201}.

\bibitem{ps2000}
N. V. Prokof'ev and B. V. Svistunov,
\emph{Two definitions of superfluid density}.
Physical Review B \textbf{61}, 11282--11284 (2000).
\href{https://doi.org/10.1103/PhysRevB.61.11282}{doi:10.1103/PhysRevB.61.11282}.

\bibitem{fs1981}
J. Fr\"ohlich and T. Spencer,
\emph{The Kosterlitz--Thouless transition in two-dimensional Abelian spin systems and the Coulomb gas}.
Communications in Mathematical Physics \textbf{81}, 527--602 (1981).
\href{https://doi.org/10.1007/BF01208273}{doi:10.1007/BF01208273}.

\bibitem{lean4}
L. de Moura and S. Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28}, Lecture Notes in Computer Science \textbf{12699}, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs}, ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\end{thebibliography}
\end{document}